\documentclass[11pt]{article}
\usepackage[a4paper,width=156mm,top=25mm,bottom=28mm,footskip=13mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black,
  pdftitle={Uniform Decidability of the First-Order Quantifier Alternation Hierarchy on Infinite Words},
  pdfauthor={Qian Peng and Peiwei Wu},bookmarksnumbered=true}
\newtheorem{mainthm}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[lemma]{Example}
\newcommand{\Sig}{\Sigma}
\newcommand{\BS}{\mathcal{B}\Sigma}
\newcommand{\B}{\mathcal{B}}
\newcommand{\Pos}{\mathcal{P}}
\newcommand{\co}{\operatorname{co}}
\newcommand{\Inf}{\operatorname{inf}}
\newcommand{\br}{\operatorname{Br}}
\newcommand{\rooted}{\operatorname{Root}}
\newcommand{\tests}{\mathcal F}
\newcommand{\Id}{\operatorname{id}}
\newcommand{\doi}[1]{\unskip\newline\href{https://doi.org/#1}{\mbox{\nolinkurl{doi:#1}}}}
\newcommand{\sect}[1]{Section~\ref{#1}}
\newcommand{\sects}[2]{Sections~\ref{#1}--\ref{#2}}
\AddToHook{env/thebibliography/begin}{\clearpage\footnotesize}

\title{Uniform Decidability of the First-Order Quantifier Alternation Hierarchy on Infinite Words}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 30, 2026}

\makeatletter
\let\papertitle\@title
\def\@title{\fontsize{16}{20}\selectfont\bfseries\papertitle\par}
\makeatother

\begin{document}
\maketitle
\begin{abstract}
Given B\"uchi automata on infinite words and an integer $k\ge1$, we decide covering, separation and membership for $\Sigma_k[<]$ and its Boolean closure. For inputs $K,L_1,\ldots,L_s$ we construct a finite cover of $K$ in the chosen fragment whenever one exists, each member disjoint from some $L_i$.

In the compactification by regular languages, write $\overline{K}$ and $\overline{L_i}$ for the clopen extensions. Positive covering fails exactly when some $x\in\overline{K}$ has, in each $\overline{L_i}$, a witness satisfying every $\Sigma_k[<]$ test true at $x$. All these comparisons must share the same $x$. We compute finitely many tests preserving realizability of every finite tree of level-$k$ comparisons and agreements with prescribed automaton labels. For $k\ge2$, rotating periods aligns two products per branch at level $k-2$, so the cuts for all branches fit in one period.

For any finite family of B\"uchi-recognizable fibers we construct an automaton recognizing comparison chains of every positive length. A single tree may mix levels $1,k$ or all three levels $1,2,3$. We compute the least sufficient quantifier bound per prenex test and, when a Boolean separator exists, the minimum number of positive tests it requires. All results extend to successor with or without a first-position predicate.
\end{abstract}

\section{The problem and the result}\label{intro}

Can a Boolean combination of scattered subword tests separate
\(x=(ab)^\infty\) from the language \(L\) of infinite binary words
with only finitely many \(b\)'s? Each word of \(L\) misses some
\(b^n\) occurring in \(x\). Yet \(y_m=(ab)^m a^\infty\) belongs
to \(L\) and agrees with \(x\) on all patterns of length at most
\(m\), since we can read each successive letter in a fresh pair
\(ab\). Adding \(b^{m+1}\) rules out \(y_m\) but leaves \(y_{m+1}\).
No finite list of patterns suffices.

With one quantifier alternation we can inspect the whole tail.
The sentence
\[
                 \exists z\,\forall t\, (t\le z\ \lor\ a(t))
\]
defines \(L\), so its negation separates \(\{x\}\) from \(L\)
in the Boolean closure of level two. No positive level-two
sentence separates in this direction. Indeed, if an
existential-universal sentence holds on \(x\), its existential
witnesses lie in the first \(m\) pairs for some \(m\). Deleting
all later \(b\)'s gives \(y_m\). The embedding of the surviving
positions into \(x\) fixes the witnesses and preserves order,
equality and letters for every choice of the universal variables.
The same witnesses therefore work in \(y_m\).

For a finite alphabet \(A\) we write \(A^\infty\) for the set of
\(\omega\)-words over \(A\). Their positions are the natural numbers
with order \(<\), equality and a unary predicate for each letter.
The fragment \(\Sig_k[<]\) allows at most \(k\) alternating quantifier
blocks starting existentially, with empty blocks permitted. Its Boolean
closure is \(\BS_k[<]\). Given \(K,L_1,\ldots,L_s\subseteq A^\infty\), a
\emph{cover} in a fragment is a finite list of its sentences
\(\varphi_1,\ldots,\varphi_t\) such that
\[
      K\subseteq\bigcup_{a=1}^t L(\varphi_a),\qquad
      \forall a\in\{1,\ldots,t\}\ \exists i\in\{1,\ldots,s\}\quad
                       L(\varphi_a)\cap L_i=\varnothing .
\]
The avoided language may depend on the sentence. We allow either list
to be empty and admit the constants true and false.

\begin{mainthm}\label{main}
One terminating algorithm takes as input \(A\), B\"uchi automata for
\(K,L_1,\ldots,L_s\), a positive integer \(k\), and a choice of
\(\Sig_k[<]\) or \(\BS_k[<]\). It decides covering and returns an
explicit list of sentences for a cover on every affirmative instance.
At the same input level it decides separation and membership and
produces a separating or defining sentence whenever one exists.
\end{mainthm}

With one forbidden language, the disjunction of a cover is a
separator. When that language is \(A^\infty\setminus K\), the disjunction
defines \(K\). With several forbidden languages it can happen that
no single one can be avoided by a separator. For instance,
\(K=\{a,b\}^\infty\) cannot be separated from either
\(\{a^\infty\}\) or \(\{b^\infty\}\), since it meets both.
Yet the tests for the occurrence of \(a\) and of \(b\) cover \(K\),
each avoiding one singleton. For each finite family of tests, failure
of covering requires one source in \(K\) that works against all the
forbidden languages, though this source may depend on the family. To
satisfy all comparisons simultaneously, we allow both the source and
its targets to lie in the corresponding clopen extensions.

The same difficulty arises in the middle of a tree. In the diagram
an arrow means that every scattered subword of its source occurs
in its target.
\[
\begin{array}{ccccc}
 &&c^\infty&&\\
 &&\downarrow&&\\
 &&\{(ca)^\infty,(cb)^\infty\}&&\\
 &\swarrow&&\searrow&\\
 (ca)^\infty&&&&(cb)^\infty
\end{array}
\]
The middle vertex allows either of the two indicated words. Each path
can be realized from \(c^\infty\), but the left leaf rules out the
middle word containing \(b\), and the right leaf rules out the one
containing \(a\). After we cut an infinite word, the remainder is
again infinite. Reversing the comparison one level lower can make
this remainder the middle vertex of just such a tree.

\subsection{From chains to branching comparisons}

Perrin and Pin~\cite[Theorem~4.1]{PerPin} relate alternation to
marked products on infinite words. Pierron, Place and
Zeitoun~\cite{PPZ} decided \(\Sig_2\)- and \(\Sig_3\)-separation
and \(\BS_2\)-membership on these words, leaving open in particular
\(\Sig_4\)-membership. Kufleitner and Walter~\cite{KW} obtained
\(\BS_2\)-membership via the alphabetic topology. Place and
Zeitoun~\cite[Remark~7.9]{PZSucc} state that covering and separation
extend to \(\Sig_1,\BS_1,\Sig_2,\BS_2,\Sig_3\).
Theorem~\ref{main} treats the positive and Boolean fragments
uniformly, including Boolean covering at level three and positive
covering at level four.

A chain in the sense of Pierron, Place and Zeitoun records the
labels along a path of comparisons. Transitivity makes every
nonempty subsequence a chain, so Higman's lemma gives regularity
over a finite label set. As observed in the extended version
of~\cite{PPZ} (\href{https://arxiv.org/abs/1511.09011}{arXiv:1511.09011},
Remark~5.6), this argument leaves open how to compute a recognizing
automaton. For fibers given by B\"uchi automata, Theorem~\ref{modelthm}
supplies one for chains of \emph{all} positive lengths (\sect{model}). The same
finite structure handles branching, where the diagram above shows
what is lost by solving the paths separately.

On finite words, Place and Zeitoun's \emph{compatible sets of
chains} (\href{https://arxiv.org/abs/1404.6832}{arXiv:1404.6832})
distinguish a common first label from a common first word.
At each rank, one word with that label and the prescribed
alphabet must start all the chains in the set. The common witness
at a branching vertex also appears in Place's
\(\Sigma\)-trees~\cite[Section~IV]{Place}.

The half-level construction of~\cite{Li} uses comparison trees,
repeated cut lifting and two precisions. Wu and Zhao~\cite{WZ}
obtain decidability for finite-word dot-depth via pointlike sets.
Barloy, Cadilhac, Paperman and Straubing~\cite[Theorems~1.1
and~5.2]{BCPS} independently give covering algorithms at all
positive half and full levels for quotienting Boolean bases of
finite idempotent index. They assume separation at the base or
first half level. Their finite-word trees allow different levels
on different edges, including bidirected comparisons.

Our finite-word results concern the integer levels of dot-depth
and Straubing--Th\'erien~\cite{PW} and group bases relative to a
basis test~\cite{PWG}. We use the grades and uniform bounds
of~\cite{PW} and adapt its finite-model stopping test to a
different convention on cuts. Early comparisons may ignore a cut
that later comparisons must respect. We prove the requisite
finite-word results here, independently of the decision theorems
in those preprints.

The role of the cut is easiest to see on a periodic tail. A branch
may leave the period at one cut and continue with a period of its
own. Choosing the source period separately for each branch would
lose the common middle vertex in the diagram. For \(k\ge2\) we
rotate periods so that two finite products per branch lie in one
class at level \(k-2\) (\sect{rotation}). One precedes the child
period and the other begins the suffix to be absorbed after it.
These agreements let us assemble \emph{one} period containing a
cut for each branch. The resulting certificates describe regular
families of trees (\sects{profiles}{certificate}). Comparing these
families with the trees admitted by finite tests tells us when to
stop adding tests (\sect{search}). The proof of the finite comparison
theorem used to check the certificates occupies \sects{rules}{existence}.

The main tree theorem fixes one input level for all edges. In
\sect{extensions} we also allow levels \(1\) and \(k\) together,
or the first three levels together, and treat successor with or
without a first-position predicate. Our blocks allow arbitrarily
many variables, whereas Henriksson and Kufleitner~\cite{HK} study
alternation with two variables. With no bound on alternation,
Place and Zeitoun~\cite[Theorem~8.1]{PZ} decide first-order separation,
and Colcombet, van Gool and Morvan~\cite{CGM} give first-order covering
even for countable ordinal words.

\section{Tests on two compact spaces of words}\label{compact}

For \(A=\varnothing\) there are no infinite words. The empty cover,
the constant false separator and the empty test family suffice.
For the rest of the paper \(A\ne\varnothing\), and \(1\) denotes
the empty finite word. Cuts of an infinite word involve two
different spaces.
\begin{itemize}
\item \(W\) is the closure of \(A^*\) in the product of all its finite
monoid quotients. We call this the \emph{finite sort}. It contains
limit points as well as ordinary finite words.
\item \(X\) is the closure of \(A^\infty\) in the truth coordinates
of all regular languages of infinite words.
\end{itemize}
The coordinates can distinguish two different ordinary infinite words
by a prefix. Both products have countably many finite discrete coordinates up to
renaming. Diagonal extraction gives compact metrizable spaces.
Every ordinary finite word is isolated in \(W\). A regular language
extends to a clopen set in the appropriate space, denoted by the
same symbol. Conversely each clopen is a finite union of cylinders,
hence such an extension by Boolean closure.

For example, a subsequence of the \(y_m\) in \sect{intro} converges
in \(X\) to a point of \(L\) agreeing with \((ab)^\infty\) on every
scattered subword test. Each test has a clopen truth set and eventually
holds along the sequence. No ordinary word of \(L\) could serve this
purpose. Requiring the ordinary witnesses to have the same letters
occurring infinitely often would already miss this obstruction.

\subsection{Products, iteration and cuts}

For a finite family of B\"uchi automata the label of a finite block
records, for each pair of states, the possible values of one bit
along paths between them. The bit says whether the path visits
an accepting state on arrival at some step. Concatenation composes
the relations and takes the disjunction of the two bits on each
composite path. The label also records the alphabet, with union as
product, and whether the block is nonempty. A run on a concatenation
of infinitely many nonempty blocks amounts to compatible paths, and
it accepts exactly when infinitely many bits are positive. Thus the
sequence of block labels determines acceptance.

In particular, to test a prefix followed by an infinite tail it
suffices to know a finite prefix label and the results of regular
tail tests from each possible starting state. This defines a continuous
action \(W\times X\longrightarrow X\). For \(p\in W\), \(p\ne1\),
infinite iteration \(p^\infty\in X\) is continuous by the same label
argument. The other power, \(p^\omega=\lim_{d\to\infty}p^{d!}\),
belongs to \(W\). Eventual periodicity in every finite quotient makes
it an idempotent. Thus \(p^\omega\) can itself be cut into finite-sort
factors, whereas \(p^\infty\) is the infinite repetition on which we
evaluate sentences. Grouping blocks and passing to limits gives
\[
        p^\omega p^\infty=p^\infty,\qquad
        (p^\omega)^\infty=p^\infty .
\]

Every \(x\in X\) admits a representation
\[
                   x=s p^\infty,\qquad p^2=p\ne1,\quad sp=s.
\]
Indeed, on an ordinary infinite word we color pairs of cuts by the
intervening label in any prescribed finite product of quotients.
Repeatedly restricting the remaining cuts to one outgoing color from
a chosen cut leaves an infinite sequence of chosen cuts. A subsequence
with the same outgoing color is homogeneous, so its loop label is
idempotent. Absorbing the first loop into the stem and repeating any
one of the remaining loops preserves all specified tests. At increasing
precisions this gives ultimately periodic approximants for every
\(x\in X\). Replacing each period by its factorial-power limit and
absorbing that idempotent into the stem leaves the point unchanged.
A convergent subsequence of the pairs now gives \(s,p\).

This construction also explains effective complementation for the
automata used here. For the transition morphism \(\mu\), each
linked pair \(s_0 e=s_0,\ e^2=e\) with nonempty loop label determines
a language
\[
        \mu^{-1}(s_0)\bigl(\mu^{-1}(e)\bigr)^\infty
\]
of arbitrary successive blocks of those labels. It has a B\"uchi
automaton guessing the cuts and requiring infinitely many completed
loops. Acceptance is constant there, decidable by checking for a
reachable cycle containing a positive bit in the loop graph.
The pairs cover all ordinary infinite words. Taking the union for
rejecting pairs constructs the complement.

Products of clopens of compatible sorts are clopen. They are compact
images with dense ordinary products, and the ordinary concatenations
are regular. Consequently any cut of a limit lifts to cuts of
approximants, since the product of arbitrarily small clopen
neighborhoods of the factors still contains all sufficiently late
approximants. This works for finitely many factorizations of one
point along the same approximants, including cuts with specified
letter markers. For instance, if \(xy=uv\) in \(W\), the two cuts
lift to the same finite words. Along a subsequence their order is
fixed, and the intervening factors have a limit \(z\). Hence either
\(x=uz,\ v=zy\), or \(u=xz,\ y=zv\).

\subsection{Marked products and logical comparison}

In each sort let \(\Pos_i\) denote the positive tests and \(\B_i\)
their Boolean closure. At level zero both consist of the two
constant tests. For \(i\ge1\), \(\Pos_i\) consists of finite unions
of marked products
\[
              U_0 a_1 U_1\cdots a_m U_m,\qquad
              U_b\in\co\Pos_{i-1},
\]
where \(\co\Pos_{i-1}\) consists of complements of positive tests
and \(m=0\) is allowed. On an infinite input only \(U_m\) has
infinite sort. Equivalently one may use gaps in \(\B_{i-1}\).

To justify both descriptions we use, on finite gaps, the lattice of tests
obtained by finite conjunctions and disjunctions, allowing constants
and shorter prefixes. In particular a universal test on an empty gap
must not require a dummy existential witness. Inductively one can use
existential tuples over the Boolean dual of the preceding positive
lattice, starting with quantifier-free formulas. On nonempty domains
renaming variables allows like quantifier blocks to be merged.

The order, equalities and letters of a chosen tuple of positions
determine its distinct markers. On the ordered sum of the gaps and
the named singletons, the remaining test is a finite union of boxes
of local tests in the remaining polarity. Indeed, with free variables
already assigned to pieces, atoms across pieces have fixed truth values,
and atoms within a piece stay there. Positive combinations distribute,
negation dualizes the boxes by De Morgan's laws, and an existential
block distributes its variables among the pieces and projects each
local box. Induction gives the assertion, including the dual case.
Conversely, quantifying the markers and relativizing each gap test
to its interval preserves polarity, since existential variables are
guarded by conjunction and universal ones by implication. On infinite
inputs we can put the resulting sentences in prenex form. Thus the
two families on \(X\) are precisely the clopen extensions of the
\(\Sig_i[<]\) and \(\BS_i[<]\) languages.

The formula description makes the positive tests a lattice, and
the ordered-sum argument gives closure under quotients by fixed
finite words. Positive tests of compatible sorts are also closed
under concatenation. For \(i\ge1\), if the finite left factor
is nonempty, its last letter serves as a marker. The right
quotient of the left language by that letter supplies the test
on the preceding interval.
The empty left factor contributes the right language when the left
test accepts \(1\). Marked products of positive products flatten
by keeping all their markers. Since the lattice contains
\(\Pos_{i-1}\) by nesting and \(\co\Pos_{i-1}\) by the zero-marker
case, every \(\B_{i-1}\) gap is allowed, as asserted. At level one
the basic tests are scattered subword occurrences.

The comparison \(x\le_i y\) means that every \(\Pos_i\) test true
at \(x\) holds at \(y\). We write \(x\sim_i y\) for mutual
preservation. Both relations are closed, and \(x\le_i y\) for
\(i>0\) implies \(x\sim_{i-1}y\), since both polarities of a
lower test are available. The box argument on two pieces uses only
finitely many local tests for each specified test. By density it
gives compatibility with products even at limit points. The quotient
by \(\sim_i\) is the compact space of truth vectors with its closed
coordinatewise order.

\begin{lemma}[Cut lifting and iteration]\label{lifting}
If \(xy\le_i z\), \(i>0\), some cut \(z=x'y'\) satisfies
\(x\le_i x'\) and \(y\le_i y'\). For nonempty \(p,q\in W\),
\(p\sim_i q\) implies \(p^\infty\sim_i q^\infty\).
\end{lemma}

\begin{proof}
Any finitely many true tests on each factor can be imposed on a
single cut of \(z\). Indeed, the concatenation of the two intersections
is a positive test true at \(xy\), hence at \(z\). Compactness of the
space of cuts gives a cut meeting all the conditions. Repeating the
argument lifts any finite number of successive cuts.

For iteration we need to play independently in corresponding
blocks of two repetitions. In a game of \(i\) alternating rounds
we allow a tuple of at most \(m\) positions per round, including
the empty tuple. With no rounds left, the relevant information
about the named positions is their atomic diagram. Starting with
the quantifier-free combinations of atoms, each further round
forms existential tuples of sizes \(0,\ldots,m\) over the dual of
the preceding lattice. We include the atomic conditions on the
previously named positions and close under finite unions and
intersections modulo truth functions. For a fixed number of names
and rounds the resulting lattice is finite.

Preservation of these tests means precisely that every tuple has
a reply preserving the remaining type in the reverse direction.
Indeed, if a tuple has no such reply, each possible reply type
is ruled out by a dual condition true of the tuple. Their finite
conjunction under the existential quantifiers separates the two
structures. Conversely, a reply with the required type preserves
each existential test by induction and hence the entire lattice.
Every given prenex test at level \(i\) occurs for some \(m\).
The allowance \(m\) per round serves only to make the local
information finite. Putting a lattice combination in prenex form
may increase the block sizes while preserving the level, so
Theorem~\ref{modelthm} optimizes a different quantity, the total
number of quantifiers per test.

On repetitions of ordinary blocks agreeing on the required family,
the local strategies play in parallel in equally numbered blocks,
using empty moves as needed. They preserve the diagrams within each
block and the order between blocks. Since the family is finite and
clopen, we can approximate both limit blocks by ordinary ones agreeing
on that family. Continuity of iteration gives the desired conclusion.
\end{proof}

\begin{lemma}[Insertion]\label{insert}
In the finite sort, for \(i>0\),
\begin{equation}\label{ins}
        v\le_{i-1}w \quad\Longrightarrow\quad
        w^{\omega+1}\le_i w^\omega v w^\omega .
\end{equation}
\end{lemma}

\begin{proof}
The extra copy in \(w^{\omega+1}\) allows us to change one unmarked
copy while leaving an idempotent power on either side. Indeed, for
a true marked product with \(m\) markers, let \(d\) be a common
idempotent exponent in a finite recognizer for that test. The power
\(w^{(m+2)d+1}\) passes the test. Among the \(m+1\) copies at positions
\(ad+1\), \(1\le a\le m+1\), one has no marker, and both outside
powers have positive exponents divisible by \(d\). Replacing this
copy by \(v\) preserves truth by downward closure of its gap test at
\(i-1\). For a limit word the marked cuts lift to ordinary powers of
approximants. A subsequence fixes the copy index and the gap, so the
same replacement applies in the limit. An empty copy can be assigned
to its gap.
\end{proof}

The extra copy of \(w\) in \eqref{ins} can matter to the labeling
monoid even though first-order tests cannot see it. Indeed, if
\(r\) is the largest quantifier rank in a finite list of such
tests, the finite quotient of rank-\(r\) types recognizes them all.
Finiteness follows inductively by recording the possible lower types
after a move. Composition follows by playing separately in each piece.
The words \(z^m,z^{m+1}\) agree for \(m\ge2^r\). With \(d\) moves
left, corresponding gaps of block indices can be kept equal in size
or both of size at least \(2^d-1\). A reply matches the distance
from a near endpoint or leaves at least \(2^{d-1}-1\) indices on
both sides, copying the offset within the matched block. This proves
aperiodicity, and in particular \(x^\omega x\sim_i x^\omega\).

The compact monoid \(W/{\sim_i}\) is separated by finite aperiodic
quotients. Indeed the finitely many two-sided word quotients of a
\(\B_i\) test are again \(\B_i\) tests. Its syntactic quotient
therefore factors through \(W/{\sim_i}\), and is aperiodic by the
rank argument. We use two consequences in these monoids. If
\(e^2=e=aeb\), iterating and taking factorial powers gives
\(e=a^\omega e b^\omega\), so \(ae=e=eb\). Also a normalized inverse
pair between fixed idempotents \(e,h\) is unique. For
\[
            ab=e,\qquad ba=h,\qquad a=eah,\qquad b=hbe
\]
and another such pair \(c,d\), the elements \(ad,cb\) are mutual
units in the local monoid with identity \(e\). Its units are trivial
by the power identity. Hence \(ad=cb=e\), which gives \(a=c\)
and \(b=d\).

\subsection{The compact obstruction}\label{obstruction}

For the input automata let \(\mu:W\to M\) and \(\nu:X\to N\) be
the label maps. The monoid \(M\) of finite labels acts on the left
on the finite set \(N\) of infinite labels by
\(\nu(sx)=\mu(s)\nu(x)\). We can take for \(N\) all vectors of
acceptance bits from the possible starting states, since feasibility
tests discard unused vectors. For a nonempty label \(m\) the loop
graphs compute the label \(\Inf(m)\) of infinite iteration. Each
label fiber is clopen. A region specified by labels is a union of
such fibers.

\begin{proposition}\label{bad}
Failure of positive covering is equivalent to the existence in \(X\)
of a tuple
\[
      x\in K,\qquad y_i\in L_i,\qquad x\le_k y_i
                          \quad (1\le i\le s).
\]
For Boolean covering replace \(\le_k\) by \(\sim_k\).
\end{proposition}

\begin{proof}
Any cover extends to the clopen regions. If the displayed tuple
exists, a positive member containing \(x\) must contain every
\(y_i\), contrary to the requirement that it avoid some \(L_i\).
Mutual preservation gives the same conclusion for Boolean members.

Conversely, if no such tuple exists, every point of
\(K\times\prod_i L_i\) fails some comparison on a single test.
That failure persists on an open neighborhood, so by compactness
finitely many tests suffice to exclude every tuple.
For each truth vector occurring in \(K\), the conjunction of its
true tests defines a candidate member of the cover. In the Boolean
case we include the negations of the false tests as well. If this
member met every \(L_i\), one point from each intersection and
the source of the vector would satisfy all the selected comparisons,
a contradiction. The argument allows empty regions. In particular,
with no forbidden languages a cover exists exactly when \(K\)
is empty.
\end{proof}

The Boolean obstruction asks that all vertices of the star in
Proposition~\ref{bad} lie in one class. For two languages, Pierron,
Place and Zeitoun~\cite{PPZ} characterize failure of Boolean
separation by an \emph{alternating pair}. Two labels \(s,t\), one
from each language, must form a chain \((st)^n\) for every \(n\ge1\).
Repeating a list of names in place of \(st\) gives a compactness
argument for any finite family of closed regions.

\begin{lemma}[Path criterion]\label{pathslemma}
Let \(D_1,\ldots,D_a\) be a finite nonempty family of closed sets in
a compact space with comparisons given by preservation of clopen tests.
They meet a common class of mutual preservation if and only if every
nonempty finite string of their names is realized by an increasing
path visiting the named sets in order.
\end{lemma}

\begin{proof}
Representatives of one class can be reused in any order. Conversely,
given \(b\) tests, consider a path repeating a listing of the sets
\(b+1\) times. Each truth bit can change only once, so one complete
listing has constant truth vector. Compactness of the product of the
sets gives a tuple agreeing on all tests at once.
\end{proof}

Pairs of names alone would not suffice. On two disjoint chains
\(x<y\) and \(u<v\) labeled \(a,b,b,a\), respectively, both \(ab\)
and \(ba\) occur, whereas \(aba\) does not.

\subsection{One family of tests for all trees}\label{model}

For fixed automata and \(k\), an infinite-word query is a finite
nonempty rooted tree with vertex labels in \(N\). Each edge from
a parent to a child asks for \(\le_k\) or \(\sim_k\). A solution
in \(X\) assigns one point of the prescribed label to each vertex.
The root is free subject to its label, and each vertex must use
the same point for all its incident edges. For a finite family
\(\tests\) of positive tests let \(V(\tests)\) consist of the pairs
\[
         \bigl(\nu(x),\{\varphi\in\tests:x\models\varphi\}\bigr)
                  \qquad (x\in A^\infty).
\]
Density gives the same pairs if we use \(X\) instead. In this
finite structure, comparison means inclusion of the second
coordinates and agreement means equality of those coordinates.

\begin{mainthm}[Uniform tests on infinite words]\label{modelthm}
Given the automata and \(k\ge1\), one can compute a finite
\(\tests\subseteq\Sig_k[<]\) such that every infinite-word query
has a solution in \(V(\tests)\) if and only if it has a solution
in \(X\). All edges use the same level \(k\). One can also compute
the least total quantifier bound \(r\) for which taking all prenex
tests at that level with at most \(r\) quantifiers suffices.
\end{mainthm}

The bound applies to each test separately, since combining tests
into a sentence can increase the number of quantifiers. What lifts
from the finite structure to \(X\) is the existence of a solution
with prescribed labels. The points of that solution need not have
the particular truth vectors chosen in the finite structure.

For the \(\Sig_k\)-chains of Pierron, Place and Zeitoun~\cite{PPZ},
it is precisely the labels that we wish to retain.
Let \(S\) be finite and let the fibers of \(\beta:A^\infty\to S\)
be given by B\"uchi automata. A nonempty string \(s_1\cdots s_d\)
is a chain if for every rank \(h\) we can find ordinary words
\(w_j\in\beta^{-1}(s_j)\) with the following property. For each
\(j<d\), every level-\(k\) test of quantifier rank at most \(h\)
true on \(w_j\) also holds on \(w_{j+1}\). The words may depend
on \(h\). Equivalently,
\[
    x_1\le_k\cdots\le_k x_d
    \quad\text{for some }x_j\in\beta^{-1}(s_j)\subseteq X
    \quad(1\le j\le d).
\]
Indeed, every finite list of tests has a common rank bound, so
compactness gives the path in \(X\). Conversely, at a fixed rank
there are only finitely many inequivalent tests. Density in the
clopen fibers recovers ordinary witnesses matching their truth values.
This argument uses all ranks. It does not identify a rank bound
with the same numerical bound on the total number of quantifiers
after prenex conversion.

The automaton has a fresh nonaccepting initial state and one
accepting state for each point of \(V(\tests)\). On the first
letter \(s\) it may enter any point whose label specifies membership
in \(\beta^{-1}(s)\). On each later letter it has the same choices
subject to inclusion of the previous truth vector in the new one.
This allows all refinements of a fiber by the labels \(\nu\).
Theorem~\ref{modelthm} makes the automaton correct for every length.

The construction of \(\tests\) faces the same difficulty as the
chain problem in \sect{intro}. For trees with comparison edges
only, let \(U\) be the language realizable in \(X\) and \(U_r\)
the language admitted by tests of budget \(r\). Compactness and
a well-quasi-order give \(U=U_r\) for some \(r\), without telling
us where to stop. We therefore approach \(U\) from below as well.
Each finite certificate proves realizability for a regular family
of trees. If \(C\) is a finite union of certified families, the
middle inclusion in
\[
                U\subseteq U_r\ \overset{?}{\subseteq}\ C\subseteq U
\]
can be checked by finite automata. Once it holds, repeated chains
and compactness recover agreement edges as well. The construction
of \(C\) starts with the question of where a branch can leave an
infinite repetition.

\section{Cofinal cuts and rotation of a period}\label{rotation}

For an idempotent \(p\ne1\), a cut of \(p^\infty\) can occur
arbitrarily far along an approximating word. We first bring all the
specified cuts into a single copy of \(p\) in the finite sort.

\begin{lemma}[Cofinal completion]\label{cofinal}
Let \(p^2=p\ne1\). For a finite or countable sequence of successive
cuts of \(p^\infty\)
let \(u_i\) be the cumulative prefixes, \(z_i\) the remaining tails
and \(t_{ij}\) the intervening factors. Thus \(u_j=u_i t_{ij}\) and
\(z_i=t_{ij}z_j\) for \(i<j\), with coherent intervening products.
There are \(r_i\in W\) with
\begin{equation}\label{completion}
   u_i r_i=p,\qquad r_i p=r_i,\qquad z_i=r_i p^\infty,\qquad
   r_i=t_{ij}r_j\quad(i<j).
\end{equation}
\end{lemma}

\begin{proof}
Ending all completions at the same block boundary ensures coherence
of the intervening products. For finitely many cuts we approximate
\(p\) by ordinary nonempty blocks with idempotent images at increasing
finite precisions. The cuts lift to the infinite repetitions of these
blocks. At a boundary at least one full block beyond the last cut,
the entire prefix has the block label by idempotence. Each completion
ends in a whole block, so appending one more preserves its label
as well. Passing to a limit gives
\eqref{completion}. The finite intersection property in the product
of the completion spaces gives the countable case.
\end{proof}

\begin{corollary}[Last gap]\label{last}
If \(p^2=p\ne1\), \(i\ge1\), \(p\le_i d\) and \(z\le_{i-1}p^\infty\),
then
\begin{equation}\label{lastgap}
                          p^\infty\le_i d z .
\end{equation}
\end{corollary}

\begin{proof}
By \eqref{completion}, all markers of a true marked product on
\(p^\infty\) fit in \(p\), with last gap \(r p^\infty\). Since
the gap test is downward closed at \(i-1\), it still holds on \(rz\).
The same argument with \(p p^\infty=p^\infty\) covers zero markers.
Thus \(p^\infty\le_i pz\le_i dz\).
\end{proof}

When we lift successive turns of \(f^\infty\) into \(p^\infty\),
the factor between two lifted cuts may occupy only part of a
turn of \(p\). Recurrence gives a factor \(t\) with \(f\le_i t\).
The step from \(t\) to a \emph{whole} rotation \(q\) of \(p\)
requires the reverse comparison \(q\le_{i-1}f\) for insertion.

\begin{lemma}[Rotation]\label{turn}
Suppose \(p,f\) are nonempty idempotents, \(bf=b\), and
\(b f^\infty\le_i p^\infty\) for \(i\ge1\). There are \(u,r\in W\)
such that
\begin{equation}\label{rotate}
             ur=p,\qquad rp=r,\qquad b\le_i u,\qquad
             f\le_i q=ru .
\end{equation}
\end{lemma}

\begin{proof}
Lemma~\ref{lifting} lets us lift the cut after \(b\), then the cuts
after successive copies of \(f\), with \(f^\infty\) still below the
remaining tail at each step. With the coherent completions of
\eqref{completion}, the cumulative prefixes and completions converge
along a subsequence to some \(u,r\). For each finite quotient in turn
we thin this subsequence to an infinite set homogeneous for the
products between pairs of boundaries. Along a diagonal subsequence
the products between any two late selected boundaries thus converge
to one \(t\). Three boundaries show that \(t^2=t\), and coherence
and closedness give
\[
       ut=u,\quad tr=r,\quad f\le_i t,\quad b\le_i u,\quad
                         f^\infty\le_i r p^\infty .
\]
Indeed, the number of intervening copies is immaterial because
\(f^a=f\) and \(bf^a=b\) for every \(a\ge1\). The completion
identities give \(ur=p,\ rp=r\), so \(q=ru\) satisfies
\[
                    q^2=q,\qquad tq=qt=q.
\]

To insert the entire rotation between copies of \(f\) by
\eqref{ins}, we need \(q\le_{i-1} f\). The comparison is automatic
at \(i=1\), so we consider \(i>1\) and write \(d=i-1\).
Since \(p=ur\) and \(p p^\infty=p^\infty\),
\(q\) is a prefix of \(r p^\infty\), and the last comparison above
reverses to \(r p^\infty\le_d f^\infty\). Lifting this prefix gives
\(q\le_d g\) for a prefix \(g\) of \(f^\infty\), hence a factor
\(f=a g c\) by \eqref{completion}.

To recover the context \(a,c\) by insertion at level \(d\), we
must control its effect one level lower. The intervening factor
\(t\) enters here a second time. Since \(f\le_i t\) gives
\(t\sim_d f\), the identity \(tqt=q\) yields \(q\sim_d f q f\).
In the quotient at \(d-1\), writing \(E=[f]\) and \(Q=[q]=[g]\),
we obtain
\[
                   E=[a]Q[c],\qquad Q=E Q E.
\]
The second identity gives \(EQ=QE=Q\), so the first becomes
\(E=(E[a]E)Q(E[c]E)\) in the local monoid with identity \(E\).
In every finite quotient the image of \(Q\) is therefore a unit
of the corresponding local monoid.
Indeed, every factor of the identity in a finite monoid is a unit,
since a right inverse makes left multiplication surjective and
hence injective, giving a left inverse as well. The finite aperiodic
quotients of \sect{compact} separate the classes and have trivial
local groups. It follows that \(Q=E\).

The power identity of \sect{compact} applied to \(E=[a]E[c]\)
gives \([a]E=E=E[c]\). Since \(af\) and \(fc\) both agree with
\(f\) at \(d-1\), inserting them separately at level \(d\) gives
\(f\le_d f a f\) and \(f\le_d f c f\). These are exactly the
two insertions needed to put \(q\) in the context \(a\,\cdot\,c\),
\[
 \begin{aligned}
   q &\sim_d f q f
      \ \le_d\ f a f q f c f
      \ \sim_d\ f a q c f\\
     &\le_d f a g c f=f .
 \end{aligned}
\]
With \(q\le_{i-1}f\) now available in all cases, one last use of
\eqref{ins} at level \(i\) gives \(f\le_i f q f\le_i t q t=q\).
\end{proof}

The completion \(r\) absorbs a further turn on the right. For
the prefix we have to be more careful. Replacing \(u\) by \(pu\)
to normalize the cut can change the target of \(b\le_i u\),
as the following example shows.

\begin{example}\label{prefixex}
The identities \(ur=p\) and \(rp=r\) alone do not imply \(pu=u\).
Take \(p=(ab)^\omega\), \(u=a\), and
\(r=\lim_{d\to\infty} b(ab)^{d!-1}\), where eventual periodicity gives
the limit in every finite quotient, \(ur=p\) and \(rp=r\), while \(pu\)
contains \(b\) and \(u\) does not. To witness all hypotheses of the
rotation lemma at index \(1\), take distinct letters \(a,c\) with
\(f=b=u=a^\omega\) and \(p=r=(a^\omega c)^\omega\). Then \(up=p\),
\(rp=r\), \(bf=b\), \(bf^\infty\le_1 p^\infty\), and \(f\le_1 ru\),
whereas \(pu\) contains \(c\) and the intervening idempotent \(t=f\)
avoids \(c\).
\end{example}

\subsection{A common phase two levels down}\label{phase}

We normalize only the cut used to rotate back. Let \(k\ge2\),
\(\ell=k-1\) and \(j=k-2\), with brackets denoting classes modulo
\(\sim_j\). For a comparison \(bf^\infty\le_\ell p^\infty\) as in
Lemma~\ref{turn}, our aim is a child period \(g\) and a factorization
\(q=T_1T_2T_3\) of the rotated parent period with
\[
                   [bA]=[T_3r]=e,\qquad g\le_\ell T_2 .
\]
Here \(A\) is the prefix moved out of \(f\) in rotating it to \(g\).
Thus \(bA\) comes before the child repetition, while \(T_3r\) begins
the suffix after the factor \(T_2\) that receives the child.
The class \(e\), or \emph{phase}, must work for every branch from
the parent. We therefore choose it before considering any child.

For a nonempty idempotent \(p\) consider the compact set of
rotation classes
\[
                    \{[vu]:p=uv,\ pu=u,\ vp=v\}.
\]
Any cut \(p=ab\) gives a normalized cut \(u=pa,\ v=bp\), with
\(vu=bpa\) idempotent. To see why a second rotation adds nothing,
suppose \(q=vu=cd\) with \(qc=c,\ dq=d\). Comparability of the
cuts of \(q\) gives just two possibilities,
\[
\begin{array}{c@{\qquad}c@{\qquad}c}
 v=cz,\ d=zu & p=(uc)z & dc=z(uc),\\
 u=zd,\ c=vz & p=z(dv) & dc=(dv)z .
\end{array}
\]
In either case normalizing the indicated cut of \(p\) squares
\(dc\), leaving it unchanged by idempotence. Conversely, the cut
\(q=vu\) rotates back to \(p\), since \(qv=v\) and \(uq=u\).

This set has a maximal class \(e\), since upper cones are closed
and compactness gives an upper bound for every chain. The identity
\((uv)^\infty=u(vu)^\infty\) holds on ordinary words by rotation
and on limit words by continuity. Moving the corresponding prefix
into the stem and absorbing a turn therefore lets us assume
\([p]=e\). Only maximality among rotations is needed.

If two idempotents agree at \(j\), each rotation of one is dominated
at \(j\) by a rotation of the other. Indeed, for \(j>0\) the normalized
two-factor cut lifts to the other idempotent. Multiplication on
the outside by the receiving idempotent normalizes the lifted cut
and preserves domination by compatibility. At \(j=0\) there is
only one class. Thus \(e\) stays maximal for every idempotent
of class \(e\).

For the cut given by \eqref{rotate} at \(i=\ell\), the pair
\(r,pu\) is a normalized cut of \(q\) in the reverse direction,
since
\[
          q r=r,\qquad (pu)q=pu,\qquad r(pu)=q,\qquad (pu)r=p .
\]
As \(f\sim_j q\), lifting this cut to \(f\) and normalizing it
gives an opposite product of class at least \(e\). That class is
itself dominated by a rotation of \(q\), hence of \(p\), so maximality
forces equality. At \(j=0\) the cut \(f=ff\) suffices. In detail,
\begin{equation}\label{phaseeq}
 \begin{gathered}
       f=AB,\quad fA=A,\quad Bf=B,\quad g=BA,\quad [g]=e,\\
                        [A]=[r],\qquad [B]=[pu].
 \end{gathered}
\end{equation}
Indeed, \(([A],[B])\) and \(([r],[pu])\) are normalized inverse
pairs between the same idempotents \([f]=[q]\) and \(e\), hence
coincide by uniqueness. Together with \(b\sim_j u\), this gives
the first of the desired phase identities, \([bA]=[ur]=e\).
For the second we lift the cut \(f=A g B\le_\ell q\) to obtain
\begin{equation}\label{pieces}
      q=T_1 T_2 T_3,\qquad A\le_\ell T_1,\quad
                   g\le_\ell T_2,\quad B\le_\ell T_3 .
\end{equation}
Since \(T_3\sim_j B\), we obtain \([T_3 r]=[pu r]=e\).
The direction of the middle comparison lets us first choose a
period serving all the child's continuations and only then find
the factor receiving it.

At \(k=2\) the phase is automatic. At \(k=3\) an idempotent's
alphabet determines its level-one theory, since repeating the
idempotent realizes every scattered subword over that alphabet.
At higher levels the alphabet no longer suffices, a distinction
that will matter when we mix levels in \sect{extensions}.

\section{Finite descriptions of simultaneous demands}\label{profiles}

The phase equations concern the products \(bA\) and \(T_3r\), but
the continuations constrain the factors separately. A cut must
therefore disappear in a comparison at level \(j\) and remain
visible at higher levels. For example, \((a,1)\) and \((1,a)\)
have the same concatenation \(a\), yet their nonempty slots differ.
We need both the ordinary finite-sort problem and a version in
which a vertex carries two consecutive slots.

A \emph{comparison tree} is a finite rooted tree with vertex labels in
\(M\). Its edges point from parent to child and have positive indices
that are nondecreasing along paths. A realization assigns a word of
\(W\) to each vertex, with its prescribed label, and satisfies
\(x\le_i y\) on each edge \(x\to y\) of index \(i\).
An \(i\)-branch consists of the child of such an edge and its
descendants, with incoming index \(i\) understood. Repeated
children are allowed. For our applications the family of trees
is given by an automaton and can have unbounded height and degree.

\begin{mainthm}[Finite demands]\label{finite}
Given a finite labeling morphism, a finite index set and a regular
language of comparison trees, it is decidable whether \emph{every}
tree of the language has a realization in \(W\). On success one
can produce a finite proof list, and on failure an unrealizable
tree and finitely many tests witnessing the failure. The same holds for two successive slots,
where labels record the two monoid values and emptiness bits. In this
case, for a specified \(j\ge1\), comparisons at indices at most \(j\)
compare the concatenations after erasing the cut. Higher indices compare
the two slots separately. There is no bound on the size of the trees
in the query.
\end{mainthm}

A failed tree always has a finite witness. Otherwise the closed
conditions on its finitely many vertices would have the finite
intersection property, giving a realization by compactness.
Accordingly the failure search enumerates query trees together with
finite families of positive tests at their edge indices. For each
vertex, regular operations on ordinary words compute all joint truth
vectors with its label, using erasure or the two slot projections as
appropriate. Clopenness and density give the same vectors in the
compact space, so consistency on the tree is a finite test.
This search runs in parallel with the proof-list search of
\sects{rules}{existence}. Only the latter is needed for
Theorem~\ref{modelthm}.

A regular tree language here can be read by a bottom-up automaton with a regular
condition on the list of child states. We may order siblings arbitrarily
and use an encoding by first child and next sibling. The queries allow
all the required orders.

\subsection{Profiles and products}

For \(k\ge2\) the high indices are \(\ell=k-1\) and \(k\), with
\(j=k-2\) as before. At \(k=1\) the only index is \(1\).
A \emph{profile} \(H\) consists of a root label \(\mu_H\) and
one regular language of permitted branches for each high index,
using only these indices. Its demands are all trees with that root
label and arbitrary finite lists of permitted branches there.
The \emph{full profile} \(H(x)\) of \(x\in W\) allows every
branch possible above that particular \(x\). Its regularity follows
from \sect{wqo}. We order profiles by inclusion of the branch
languages with equality of root labels. Thus \(H\subseteq H(x)\)
means that \(H\) is \emph{usable} at \(x\), or realized by \(x\).
All its branches can then be attached independently at this fixed root.

The product of two profiles has the product root label. Its branches
are the pointwise products of branch labelings on the same shape
with identical edge indices. The usefulness of this operation is
the identity
\begin{equation}\label{profileproduct}
                        H(xy)=H(x)H(y).
\end{equation}
Multiplying witnesses gives the inclusion from right to left.
For the other inclusion Lemma~\ref{lifting} propagates the cut
\(x\cdot y\) down each edge, with the same cut at the parent for
all its children. In particular \(H\subseteq H_1\cdots H_a\)
makes \(H\) usable at any product of respective realizers of the
\(H_i\).

For \(k\ge2\) write \(B\to C\) if every demand of \(C\), viewed as
a single incoming \(\ell\)-branch, is permitted by \(B\). Thus
\(x\le_\ell y\) gives \(H(x)\to H(y)\). If \(B\) is usable at
\(x\) and \(B\to C\), some \(y\) with \(x\le_\ell y\) realizes
\(C\). In fact finitely many demands for \(y\) combine by taking
all their root branches together. For a single demand feasibility
is closed by compact projection of the assignment space. The finite
intersection property now gives the common \(y\).

\subsection{Regularity and compact selection}\label{wqo}

It remains to explain why the full profile of a single word
has a finite description. A quasiorder is a
well-quasi-order (wqo) if every infinite sequence has an increasing
pair. It then has infinite increasing subsequences by the two-color
subsequence argument of \sect{compact}. Every upward closed set
has a finite basis, since otherwise one could choose successive
elements outside the earlier upward cones. Finite products preserve
this property of being wqo.

For finite sets, domination means that every member of the first
set lies below some member of the second. This again yields a wqo.
In a bad sequence of sets one member of the first set is missed
by infinitely many later sets. Repeating the argument on those
sets would give a bad sequence of members.

For rooted trees over a wqo we use \emph{weak maps}. The root
may start anywhere, children map to descendants or to the same
vertex, and labels may increase. If these trees admitted a bad
sequence, we could minimize each successive tree size subject
to bad continuation. The immediate child subtrees of that sequence
form a wqo. Indeed, a bad sequence of these could be thinned to
increasing parent indices, since each finite prefix supplies only
finitely many subtrees. Replacing the sequence from the first such
parent onwards by these subtrees would contradict minimality,
since any earlier tree mapping into a replacement also maps into
its parent. Comparing root labels and finite sets of child subtrees
now gives an increasing pair of the original trees.

An \(i\)-branch has a skeleton of \(i\)-edges from the root.
Each vertex is marked by its \(M\)-label, ordered by equality,
and the sets of higher branches there, ordered recursively as
above. Realizability above \(x\) is downward closed by transitivity
and reuse of witnesses. The permitted branches can therefore be
recognized by excluding the upward cones of the finite forbidden
basis. For each forbidden tree, bottom-up flags record which of
its subtrees map at or below a vertex, recursively checking the
higher markings.
Thus the full profiles are regular. The same argument applies to
trees labeled in \(N\) with all edges at \(k\), including the
incoming edge from a fixed \(x\in X\). In this case there is just
one skeleton. Collapsed edges reuse a point by reflexivity.

\begin{samepage}
\begin{lemma}[Finite selection]\label{select}
Each word has an open neighborhood throughout which all full profiles
are contained in its own. The same holds for the label and language
of \(k\)-branches realizable above a point of \(X\). For a compact
family of tuples of such words, finitely many actual tuples dominate
the entire family, coordinate by coordinate.
\end{lemma}
\end{samepage}

\begin{proof}
For any fixed branch, the points above which it is realizable
form a closed set by compact projection. Near a given word we
can therefore fix its label and exclude the finitely many
generators of its forbidden branches. Each tuple in the compact
family now dominates every tuple in the product of its coordinate
neighborhoods. The centers of a finite subcover give the required
selection without computing a forbidden basis.
\end{proof}

\subsection{A joint test on products}\label{joint}

Given finitely many pairs \((B,C)\) of high profiles, we ask for a
single \(\B_j\) class \(e\) such that each pair has realizers \(b,c\)
with \([bc]=e\). We allow \(e\) to be nonidempotent. The periods
reconstructed later have class \(e^\omega\), which absorbs \(e\)
on both sides.

For each pair let \(D(B,C)\) be the compact set of two-slot words
whose slots realize \(B,C\), respectively. When \(j>0\),
Lemma~\ref{pathslemma} reduces the common class problem to paths
through these sets, with comparisons after erasure at \(j\).
Each nonempty string of pair names gives a path of \(j\)-edges.
At each vertex we allow arbitrary finite demands from both named
profiles. Each branch becomes a higher branch on its own slot,
with the unused slot carrying its root label throughout.
Separate comparison above \(j\) makes this encoding exact. In one
direction the unused word can stay constant, and in the other any
realization projects to the requested slot.

These trees form a regular query. One guesses the marked path and
the pair names and checks the attached branches in their respective
automata. The affirmative search of Theorem~\ref{finite} certifies universal realizability.
For each fixed path, compactness realizes all the demands at its
vertices at once, since finite lists can be combined. The path
criterion then gives the common class. Conversely, such a class
supplies realizations of every query tree. At \(j=0\) there is only
one class and separate one-slot tests suffice. In particular a single
profile is checked by applying the one-slot theorem to all its demands
and then using compactness.

\section{A finite certificate for infinite words}\label{certificate}

For now every edge asks for \(\le_k\). We work with whole subtrees
so that cutting at a vertex leaves the same cut available for all
its children. A branch above a point omits the point itself and
includes the first successor and all its descendants.

For a label \(a\) and a tree language \(Y\), write \(\rooted(a,Y)\)
for the trees with root label \(a\) and an arbitrary finite list
of child subtrees from \(Y\), including the empty list. For a
profile \(H\), let \(\br(H)\) be its permitted \(k\)-branches,
viewed as \(M\)-labeled trees. Adjoining the root gives the language
\[
             H^\bullet=\rooted(\mu_H,\br(H)).
\]
All internal edges of these trees have index \(k\). For \(x\in X\)
write \(Y(x)\) for the \(N\)-labeled branches realizable above \(x\).
Tree languages are multiplied on identical ordered shapes, using
the monoid product at each vertex and the left action for the final
\(N\)-label. These products are regular for regular inputs. An
automaton guesses all the component labels at a vertex and checks
the component automata in parallel.

\subsection{States, exits and the initial query}\label{states}

At \(k\ge2\) a state \((P,Y)\) records two properties of a possible
period. The profile \(P\) describes finite comparisons that it can
support. Its label \(m\) is nonempty and idempotent, and
\(P\subseteq PP\). The regular language \(Y\) describes the
\(N\)-labeled branches required above its infinite repetition.

One joint test of \sect{joint} links all the states and exits of
a finite certificate. For every state it contains the pair \((P,I)\),
where \(I\) has label \(\mu(1)\) and no permitted branches.
The nonemptiness bit forces \(1\) as the only realizer of \(I\).
If \(e\) witnesses the joint test, the assertion attached to a
state is the following simultaneous realization property.

\begin{quote}
For each finite list of members of \(Y\), there is one nonempty
idempotent \(V\) realizing \(P\) with \([V]=e^\omega\) such that
all the listed branches are realizable above \(V^\infty\).
\end{quote}

For example, the period \(p=(ab)^\omega\) admits two exits at
level two,
\[
              p^\infty\le_2 p\,a^\infty,\qquad
              p^\infty\le_2 p\,b^\infty .
\]
Both follow from \eqref{lastgap}, since each new tail is below
\(p^\infty=x\) at level one. In \sect{intro} the choice of \(m\)
in \(y_m\) depended on the existential witnesses of one sentence.
Here \(y_{d!}\) converges to \(p\,a^\infty\) in the clopen extension
of \(L\). This single point satisfies \emph{every} positive level-two
test true at \(x\), giving the obstruction of Proposition~\ref{bad}.
No ordinary word of \(L\) can do this, even for the tests \(b^n\).

For deeper branches each new tail must itself serve a whole
subtree. An \emph{exit} specifies how a branch leaves the parent
period for a child state \((Q,Y')\) of label \(n\). The seven
profiles of an exit correspond to the factors of \sect{phase}
as follows.
\[
 \begin{array}{c|ccccccc}
   \text{profile} & D & U & C & \widehat T_1 & \widehat T_2 & \widehat T_3 & R\\ \hline
   \text{word}    & b & u & A & T_1 & T_2 & T_3 & r
 \end{array}
\]
The certificate stores only the profiles. The three comparisons
and the factorization of the parent period impose
\begin{equation}\label{exits}
 \begin{gathered}
        D\to U,\qquad C\to \widehat T_1,\qquad Q\to \widehat T_2,\\
             P\subseteq U \widehat T_1 \widehat T_2 \widehat T_3 R .
 \end{gathered}
\end{equation}
The products to be aligned contribute the pairs \((D,C)\) and
\((\widehat T_3,R)\) to the joint test. The exit serves the trees
in the product
\begin{equation}\label{output}
           \br(P)\ D^\bullet\ C^\bullet\ \rooted(\Inf(n),Y').
\end{equation}
A leaf of this product requires no request at the child state.
For a branching tree, \emph{all} children of the last factor are
requested together. At each state the union of the products of its
finitely many exits must contain \(Y\).

With initial state \((P,Y)\) and realizable stem profile \(S_0\),
the certificate describes the language
\begin{equation}\label{initiallanguage}
          S_0^\bullet\ \rooted(\Inf(m),Y).
\end{equation}
The profile inclusions, arrows and service conditions are regular
tree inclusions. Finite proof lists from Theorem~\ref{finite}
justify the joint and stem tests. In particular the certificate
never has to specify \(e\) itself.

\subsection{Soundness and a single period for all exits}\label{soundinf}

We prove the assertion of \sect{states} by induction on the
largest number of vertices along a path in a requested branch,
with height zero for the empty list. The pair \((P,I)\) gives a
realizer \(w\) of \(P\) in class \(e\). Since \(P\subseteq PP\),
every branch splits on its original shape over any positive number
of copies. Thus every positive power of \(w\) realizes \(P\), and
so does \(w^\omega\) by closedness. This idempotent serves the
empty list and has class \(e^\omega\), even if \(e\) itself is
not idempotent.

For a list of \(s>0\) branches we build one block per branch.
The last factor of \eqref{output} constrains the choice of child
period in each block.

\begin{samepage}
In a factorization \(d,c,a,z\) of the branch, all immediate
subtrees of \(z\) lie in \(Y'\) and have smaller height. By
induction a \emph{single} idempotent \(W'\) of class \(e^\omega\)
realizes \(Q\) and serves all these subtrees above \((W')^\infty\).
Since \(Q\) has label \(n\), this realizes \(z\) at its prescribed
root \((W')^\infty\). The direction of \(Q\to\widehat T_2\)
matters here. It gives a realizer \(t_2\) of \(\widehat T_2\)
with \(W'\le_\ell t_2\) for \emph{this} choice of \(W'\).
\par
\end{samepage}

The joint test supplies realizers \(b,A\) of \(D,C\) and \(t_3,r\)
of \(\widehat T_3,R\) with \([bA]=[t_3r]=e\). The other arrows in
\eqref{exits} give realizers \(u,t_1\) of \(U,\widehat T_1\) with
\(b\le_\ell u\) and \(A\le_\ell t_1\). Since comparison at
\(\ell\) gives agreement at \(j\), we have \([ut_1]=[bA]\) and
\([t_2]=[W']\). Indexing the blocks in list order, we obtain
\[
\begin{aligned}
 B_h&=\underbrace{u_h t_{1,h}}_{[u_h t_{1,h}]=e}\,
       \underbrace{t_{2,h}}_{[t_{2,h}]=e^\omega}\,
       \underbrace{t_{3,h}r_h}_{[t_{3,h}r_h]=e},&
              F&=B_1\cdots B_s,\\[3pt]
 b_hA_h&\le_\ell u_h t_{1,h},\qquad W'_h\le_\ell t_{2,h},&
              V&=F^\omega .
\end{aligned}
\]
Each \(B_h\) realizes \(P\) by \eqref{exits} and has class
\(e e^\omega e=e^\omega\). Both the product \(F\) and our common
period \(V\) retain this class, the label and the profile \(P\).

For the exit in block \(h\) we suppress its subscripts. The child
period enters at \(t_2\), so the suffix we must absorb starts at
\(t_3r\). With \(J=B_1\cdots B_{h-1}\) and \(Z\) the remainder
starting at the chosen block, we have
\[
 V^\infty=F^\infty=JZ,\qquad
 Z=u t_1 t_2 Z',\qquad Z'=t_3r\, B_{h+1}\cdots B_s F^\infty .
\]
Since \([F]=[W']\), Lemma~\ref{lifting} gives
\(F^\infty\sim_j(W')^\infty\). Writing the latter repetition as
\(W'(W')^\infty\) exposes a first copy of class \(e^\omega\).
It absorbs each remaining whole block at level \(j\) and then
\(t_3r\), since \(e e^\omega=e^\omega\). Thus
\(Z'\sim_j(W')^\infty\) even for \(h=s\), when \(t_3r\) is
followed directly by \(F^\infty\). At \(j=0\) the agreement is
automatic.

\begin{samepage}
The two applications of the last-gap argument have different roles.
At level \(\ell\), \eqref{lastgap} recovers the child repetition
inside the chosen block. With the prefix comparisons this gives
\[
        (W')^\infty\le_\ell t_2 Z',\qquad
                   bA(W')^\infty\le_\ell Z .
\]
Consequently \(JbA(W')^\infty\le_\ell JZ=V^\infty\). This is the
tail comparison required by \eqref{lastgap} at level \(k\), now
with the common parent period. We obtain
\[
                     V^\infty\le_k VJ bA(W')^\infty .
\]
\end{samepage}
The prefix \(J\) consists of whole blocks, possibly none, so \(VJ\)
realizes \(P\). We may therefore realize the four factors according to
\[
\begin{array}{c|cccc}
\text{factor} & d & c & a & z \\ \hline
\text{realization} & \text{above } VJ & \text{at } b & \text{at } A & \text{at } (W')^\infty
\end{array}
\]
In their vertexwise product the displayed comparison and transitivity
give the incoming edge, and compatibility gives every internal edge.
Each branch uses its own cut, yet all start at \(V^\infty\).
A single stem realizer in \eqref{initiallanguage} completes the
realization of the initial tree.

\subsection{Completeness and finite choice of states}\label{completeinf}

There are three finite choices to justify. For a fixed phase we
need finitely many periods, and at each such period finitely many
exits must serve all possible branches. We must also remove dependence
on the initial infinite word. We describe the first two choices
at one root \(x\in X\).

In a representation \(x=s p^\infty\) we may arrange that \([p]=e\)
is maximal among its rotation classes by \sect{phase}. Lifting
\(s\cdot p^\infty\) down any tree realized at \(x\), with the same
parent factorization for all children, separates off the stem profile
\(H(s)\). Thus \eqref{initiallanguage} suffices for every such tree
if the initial state is \((H(p),Y(p^\infty))\).

As \(p\) ranges over all nonempty idempotents of class \(e\), its
state has the form
\[
                   P=H(p),\qquad Y=Y(p^\infty).
\]
The parameter space is compact, \(P=PP\) by
\eqref{profileproduct}, and the languages are regular by \sect{wqo}.
Lemma~\ref{select} and continuity of iteration give finitely many
actual states dominating them in both coordinates. We include the
initial state as well. At every selected period \(e\) is still maximal.

To find the exits at a selected \(p\), consider any branch in \(Y\).
Lifting \(p\cdot p^\infty\) down the incoming edge and through the
branch yields \(d\in\br(P)\) and a residual tree. Its root has a
representation \(b f^\infty\) with \(bf=b,\ f^2=f\ne1\). The
incoming comparison and its reversal one level lower give
\[
         p^\infty\le_k b f^\infty,\qquad b f^\infty\le_\ell p^\infty .
\]
The second comparison permits the rotation
\eqref{rotate}--\eqref{pieces}. Since
\(f^\infty=A(BA)^\infty=A g^\infty\), the cut
\(b\cdot A\cdot g^\infty\) lifts down every edge of the residual
tree and supplies the other three factors \(c,a,z\) of
\eqref{output}. With the full profiles of the seven words in
\sect{states} and the child state of \(g\), the product condition
in \eqref{exits} follows from \(u q r=p\) and \eqref{profileproduct}.
The three comparisons give the arrows, and both pairs meet class
\(e\) by \([bA]=[T_3r]=e\).

Now let the branch vary, keeping \(p\) fixed. All tuples satisfying
the equations, comparisons and class conditions above, including
\(g^2=g\ne1\), form a compact set when no branch is prescribed.
Lemma~\ref{select} applied to the seven profiles, \(H(g)\) and
\(Y(g^\infty)\) supplies finitely many dominating tuples. Selecting
\emph{actual tuples} keeps the product, arrows and phase conditions
valid together. A dominating tuple still serves the original branch,
since it retains \(c,a,z\), agrees on the root labels and leaves
\(d\) at the fixed \(p\). Only the child state now needs replacement
by a selected state dominating it. Enlarging the left profile in
\(Q\to\widehat T_2\) preserves the arrow, and enlarging \(Y'\)
preserves service. All pairs still use the same \(e\).

The selection of roots is independent of these two choices. Applied
directly on \(X\) to the labels and \(Y(x)\), Lemma~\ref{select}
gives finitely many roots dominating all others. We can therefore
select those roots \emph{before} choosing their phases. A separate
certificate at each selected root suffices, and different certificates
may use different classes \(e\).

\subsection{Level one}\label{one}

At level one the reverse comparison imposes no condition on the
tail. The certificate retains \(P\subseteq PP\) and
\eqref{initiallanguage}, with ordinary profile realizability of \(P\)
in place of the class conditions. An exit uses a realizable profile
\(D\) and a child \((Q,Y')\) of label \(n\). Its product is
\[
                   \br(P)\ D^\bullet\ \rooted(\Inf(n),Y').
\]
Once powering has supplied an idempotent realizer \(V\) of \(P\),
any realizer \(b\) of \(D\) works for this exit. The height
induction supplies a child
\(W'\) serving all immediate subtrees of the last factor. Since
\(b(W')^\infty\le_0 V^\infty\), \eqref{lastgap} gives
\(V^\infty\le_1 V b(W')^\infty\). The product of the branch above
\(V\) and the two rooted assignments realizes the requested branch.
Conversely, after lifting \(p\cdot p^\infty\), we split the first
residual word into stem and period and propagate the cut down the
residual tree. Finite selection now ranges over all nonempty
idempotents, with no restriction on the recurrent alphabet.

\section{Finding the tests and constructing the cover}\label{search}

We can now compare the two approximations from \sect{model}.
A finite family of tests may admit extra trees, while a finite
collection of certificates may account for only some of the
realizable ones. Since both languages are regular, we can detect
when they coincide without knowing in advance how large a test
will be needed.

\subsection{A stopping test for all tree sizes}

Let \(\tests_r\) consist of the prenex positive level-\(k\) tests
with at most \(r\) quantifiers, using canonical variable names and
one matrix per Boolean truth table on the atoms. This finite family
includes the constants and can be enumerated effectively. As in
\sect{model}, let \(U_r\) and \(U\) consist of the trees with
comparison edges only that have solutions in \(V_r=V(\tests_r)\)
and in \(X\), respectively. A bottom-up automaton for \(U_r\) stores
the possible points at a vertex. A point of the prescribed label
qualifies if each child has some possible point dominating it.

Both \(U\) and \(U_r\) are downward closed under the weak tree maps
of \sect{wqo} with labels ordered by equality, since assignments
pull back by transitivity and reflexivity. Hence the complement of
\(U\) has a finite basis. Each generator fails in some \(V_r\).
Otherwise compactness would give a simultaneous limit of assignments
at its finitely many vertices satisfying every positive comparison.
Since \(U\subseteq U_r\) and the \(U_r\) decrease, a single \(r\)
excludes all the generators, so \(U_r=U\).

The algorithm enumerates pairs of an integer \(r\ge0\) and a finite
collection of certificates from \sect{certificate}, including their
proof lists, in order of total encoding length. For each valid
collection with union \(C\) of certified languages, the regular
inclusion test \(U_r\subseteq C\) certifies equality throughout
\[
                         U\subseteq U_r\subseteq C\subseteq U .
\]
The finite basis argument supplies such an upper approximation,
and \sect{completeinf} supplies the finite collection below it.
Thus the search terminates. Among \(0\le a\le r\), the least \(a\)
with \(U_a\subseteq U_r\) is the least sufficient bound.

Agreement edges require no increase in this bound. Suppose a tree
with both kinds of edges has a solution in \(V_r\). Contracting the
agreement edges groups together points with equal vectors. Given
any \(b\) positive tests, we replace each component by a chain
listing all its vertex labels \(b+1\) times. A comparison links
the end of each parent chain to the start of each child chain.
Copying the original points gives a solution in \(V_r\), hence the
expanded tree has a solution in \(X\). In each chain an entire
listing has constant truth vector on the \(b\) tests, as in
Lemma~\ref{pathslemma}. One such listing per component suffices,
since transitivity preserves the comparisons between components.
Compactness in the original finite product gives agreement on all
tests at once, and projection gives the converse. The bound in
Theorem~\ref{modelthm} remains minimal since the comparison trees
alone already require it.

All operations here are effective. For \(V_r\), B\"uchi automata
test nonemptiness of each joint label and truth cell. A valid
assignment has one track per free variable, marked at exactly one
position. Atoms are regular, complements are relative to valid
tracks, and Boolean operations extend smaller track sets to valid
joint assignments first. Quantified tracks are projected only from
valid assignments. Complementation is as in \sect{compact}, and
emptiness reduces to finding reachable accepting cycles.
Regular tree inclusions reduce to emptiness after determinization
and complement. Each candidate contains the finite proof lists for
all its auxiliary queries, so checking it terminates even if an
asserted inclusion is false. The level may be encoded in binary.
We obtain no elementary bound on running time or output size.

\subsection{Synthesis}\label{synthesis}

Each point of \(V_r\) with label in \(K\) determines a cone of
points with larger or equal vector, or an equal-vector cell in
the Boolean case. If one such set meets
all the \(L_i\), the corresponding star, using agreement edges
in the Boolean case, has a solution in \(V_r\). By
Theorem~\ref{modelthm} and Proposition~\ref{bad}, no cover exists.
Otherwise the conjunction of the true tests defines each cone,
and the full list of signed tests defines each Boolean cell.
These sentences cover \(K\), and each avoids at least one \(L_i\).
The same structure works for all regions that are unions of label
fibers, including the cases of an empty source or forbidden list.

With a single forbidden language the disjunction of the covering
sentences is a separator in the same fragment, the empty disjunction
being false. For the forbidden language \(A^\infty\setminus K\) this
separator defines \(K\), completing the reduction of Theorem~\ref{main}
to Theorem~\ref{finite}.

\subsection{The least number of positive tests}\label{budget}

A Boolean separator can be measured by the number of distinct
positive sentences supplied to its Boolean function. Constants
cost zero. The following application uses the alternating-chain
principle of difference hierarchies~\cite{CPP} and the two choices
of initial bit as in the finite-word setting of~\cite{Li}.

\begin{corollary}\label{minimum}
For two B\"uchi languages \(K,L\) and \(k\ge1\), one can compute
the minimum number of \(\Sig_k[<]\) tests in a Boolean separator
of \(K\) from \(L\), with value \(\infty\) if none exists.
For a finite minimum one can construct an optimal list of tests
and a Boolean function.
\end{corollary}

The minimum is unbounded even for \(k=1\) over two letters.
For \(0\le i\le m\) let \(x_i=b^i a^\infty\). Let \(K\) consist
of the \(x_i\) with even \(i\) and \(L\) of those with odd \(i\). Along
\(x_0\le_1\cdots\le_1 x_m\) every separator changes value \(m\)
times. The \(m\) tests for at least \(t\) occurrences of \(b\),
\(1\le t\le m\), attain the bound by accepting even parity.

More generally, each positive input can change at most once on an
increasing chain. To count the changes forced on the output we
must also allow for either initial value of the Boolean function.
Conversely, the thresholds for the number of forced changes will
themselves supply positive tests. This measures distinct inputs,
irrespective of the length of their formulas.

\begin{proof}
A vector in \(V_r\) occurring on both sides forces the value
\(\infty\) by \sect{synthesis}. Otherwise the distinct vectors,
ordered by inclusion, have consistent demands, \(1\) on vectors
from \(K\) and \(0\) on those from \(L\), with the others free.
For \(b\in\{0,1\}\) and a vector \(v\), we count changes along
increasing chains of constrained vectors at or below \(v\).
Starting with \(b\), we read the demanded bits in order, counting
also a change from \(b\) to the first bit. Let \(d_b(v)\) be the
maximum count, with the empty chain contributing zero. With
\(m_b=\max_v d_b(v)\) and empty maximum zero, the desired minimum is
\[
                              \min(m_0,m_1).
\]

Indeed, let \(b\) be the value of any separator on \(m\) tests
at the all-zero input. Each constrained vector of a chain has
a label witnessing its demanded bit. Theorem~\ref{modelthm}
realizes the path of these labels in \(X\). Although the particular
vectors need not lift, the demanded bits do, since separation
extends to the clopen regions. Starting from the zero vector,
each of the \(m\) tests changes at most once along this path.
Thus \(m\ge m_b\), even for tests outside \(\tests_r\).

Conversely \(d_b\) is increasing, and on a constrained \(v\)
a maximizing chain can end at \(v\) by appending it if necessary.
Hence \(b\) toggled \(d_b(v)\) times is the demanded bit. Each of
the \(m_b\) thresholds \(d_b\ge a\), \(1\le a\le m_b\), is an
upset, expressible as a disjunction of positive cones as in
\sect{synthesis}. Their parity with initial bit \(b\) meets all
demands.
\end{proof}

Two features of the construction admit extensions. We can change
the signature used to inspect a word, and we can vary the level
of comparison along a tree. We give the proofs in
\sect{extensions}, once the finite demand theorem is available.

\subsection{Adding successor, with or without the first position}\label{succ}

We denote binary successor by \(S\) and the unary first-position
predicate by \(\min\). On infinite words the last-position and
empty-word predicates are constantly false. Kufleitner and
Lauser~\cite[Theorem~17]{KL} characterize membership at the first
Boolean level with \(S\) and \(\min\).

\begin{corollary}\label{strong}
Theorems~\ref{main} and~\ref{modelthm} and Corollary~\ref{minimum}
hold for each of the signatures \([<,S]\) and \([<,S,\min]\),
for every input \(k\ge1\).
\end{corollary}

The proof in \sect{succproof} uses one coding for the entire tree.
At level one without \(\min\) the code must hide the beginning of
the word. For example, \((ab)^\infty\) and \((ba)^\infty\) are
suffixes of one another. Adding a prefix preserves every existential
test without \(\min\), so even Boolean combinations of these tests
cannot tell the words apart. Marking the \emph{starts} of short
factors of idempotent image lets us insert copies \emph{before}
the original factor and read the code by looking only to the right.

\subsection{Using level one together with a higher level}\label{mixed}

For order alone, the level-one theory of a finite-sort idempotent
depends only on its alphabet. Every scattered word over that
alphabet occurs, by taking enough copies. This allows a new
period to be chosen after a level-one edge.

\begin{corollary}\label{twolayers}
In each of the three signatures, for any input \(k\ge2\), the
uniform test conclusion holds when each edge independently asks
for comparison or agreement at level \(1\) or \(k\). Use one test
family per level, interpreting an edge on the corresponding
coordinates. The least common total quantifier bound is computable.
\end{corollary}

A simple change of the tree underlies the proof in \sect{mixedproof}.
For instance, \(x\le_k y\le_1 z\) can be replaced by the two edges
\(x\le_k y\) and \(x\le_1 z\), since \(x\sim_1 y\). Even at a common
prenex bound we can move the lower edges to the tops of the higher
components in this way, leaving only nondecreasing indices along
paths. At the shared vertex the two truth vectors must still come
from one word.

\subsection{The first three levels together}\label{three}

The alphabet of an idempotent also determines the phase needed
for an exit at level three. Since the phase for an exit at level
two is automatic, both kinds of blocks can occur in one period.

\begin{corollary}\label{firstthree}
In each of the three signatures one can compute joint tests
and the least common quantifier bound for all finite labeled
trees of comparisons and agreements with edge levels in
\(\{1,2,3\}\), chosen independently.
\end{corollary}

The proof in \sect{threeproof} uses only the alphabet to match the
tails of different blocks. At level four the same construction
would require agreement at level two. Even after rotation, periods
with the same alphabet can be distinguished by the lengths of the
runs of \(a\)'s between consecutive \(b\)'s. The example at the end
of that proof shows why no finite refinement of the alphabet label
determines all the required phases.

\section{Finite demands and their proof rules}\label{rules}

The stopping test still depends on the affirmative direction of
Theorem~\ref{finite}. If every tree in a regular family is realizable,
we need a finite proof of that fact. Each row of such a proof allows
arbitrarily many branches at one root. To insert a middle factor
at index \(i>1\) we must justify a comparison at \(i-1\). This
may require a later row, so we need a measure on the requests
themselves. Let \(n\ge1\) be the largest comparison index.

There are two separate finiteness issues. To check a proposed
list we need only regular inclusions and the descent argument
below. To prove that such a list exists, we first control what
can appear at a limit of products (\sect{enlarge}), then describe
the branch languages by bounded templates (\sect{grids}).
At a fixed index the grade bounds the depth of successive
enlargements. A row can retain information from a lower grade
without any further enlargement. The bound we obtain at one
word must still work when the templates grow wider (\sect{uniform}),
since we choose the widths only in \sect{existence}.

\subsection{Words with a distinguished cut}\label{slots}

The one-slot space is \(W\). For two slots we use the closed
subspace of the profinite monoid on letters tagged \(1,2\) where
the tags are nondecreasing. Projection onto the slots and
concatenation of the tagged copies identify this space continuously
with \(W\times W\). A product is valid if its combined tags remain
nondecreasing. The finite labels record validity, slot support
(the set of nonempty slots), both monoid images and the alphabet
after erasure. One-slot labels also record the alphabet. Invalid
products go to a zero of the ambient finite monoid. If the query
uses coarser labels, a realization may choose refinements, which
the final query test projects away. All words and rows under
consideration have valid labels.

Up to index \(j\) a comparison sees only the erasures. A cut lifts
first to the compared erasure by Lemma~\ref{lifting}, then to the
tagged word by ordinary approximation. Above \(j\) the slots split
separately. These indices are at least two, so comparison preserves
emptiness in each slot, even in the split factors. The lifted cut
is therefore valid. Products preserve comparisons whenever both
products are valid. At the change of convention, concatenating the
lower equivalent slots still gives agreement one index lower.

A tagged word with a valid square occupies at most one slot.
At a high insertion the middle root must have the same slot
support as the powered word. This matters precisely at the change
of convention, where the premise of \eqref{ins} concerns erasures
and we need it in each slot. Above the change we can
apply \eqref{ins} slotwise. At low indices we apply it directly
to erasures, so the intermediate sandwich of old and middle roots
need not itself be a valid tagged word. Validity is required for
the products at the actual vertices.

\subsection{Requests, permissions and grades}\label{requests}

A comparison tree specifies what the words must realize. A
\emph{request} adds numerical grades to justify recursive calls
among rows. These grades impose no further condition on the words.
Their role is to allow certain calls to reset a grade, even to an
arbitrarily large value, while decreasing the request as a whole.

An \((n+1)\)-request is a label. Recursively, a \(t\)-request
consists of a nonempty finite skeleton of \(t\)-edges, a local
\((t+1)\)-request at every vertex and a natural number \(h_t\)
at its overall root, called its grade. Grades include zero.
A \(t\)-branch drops this last root grade. Thus a vertex with incoming
index \(t\) carries exactly the grades of indices greater than \(t\).

A \emph{transfer} preserves all labels and the entire shape, including
edge indices. At \(n+1\) it is equality. For a \(t\)-request the
higher requests at every skeleton vertex must themselves be related
by transfer, and one of the following conditions must hold.
\begin{itemize}
\item All higher grades everywhere are unchanged and \(h_t\) does
not increase.
\item The vector of maxima of the higher grades over the whole
request, highest index first, decreases strictly in lexicographic
order. Then \(h_t\) may be reset freely.
\end{itemize}
For a \(t\)-branch only the recursive higher transfers at the
skeleton vertices remain, since there is no grade at \(t\).

When automata read a request we group siblings by incoming index.
Within a group any order is allowed. This convention changes no
realization. In the query inclusion one may instead filter the
child list separately for each index, retaining its relative order.

A \emph{row} specifies a valid root label, the vector
\((h_n,\ldots,h_1)\) and regular languages \(L_t\) of graded
\(t\)-branches. It supports arbitrary finite lists of these branches
simultaneously at its root. The product \(\odot\) multiplies labels
pointwise on identical shapes with identical grades, discarding
invalid products. Every consecutive subproduct of a valid product
is valid as well.

\subsection{Checking an ordered list}\label{list}

Each row has a justification by one of the rules below. Ordinary
premises must precede the row, whereas a side test can use any row
of the list. The distinction matters when a word must accommodate
a new factor between two powers of itself.

\paragraph{Atoms.}
An atom is the empty word or one possibly tagged letter \(w\),
with its label and arbitrary grades. For every permitted branch
of incoming index at least two, the test checks realizability from
\(w\) among the finitely many taggings of its erasure. On low
edges any retagging is possible, as for the letter \(a\) in
\sect{profiles}, whereas high edges fix the tagging. In one slot
the label stays constant. A bottom-up computation filters the
possible taggings by the vertex label and the choices for the
children. For a permitted \(1\)-branch the alphabet at its root
must contain the erased alphabet of \(w\), and some \(h_1\) must
make that branch a request supported by the list.

\paragraph{Weakening, promotion and product.}
With root label unchanged, the branch languages may shrink and
the grade vector may increase weakly in lexicographic order,
highest index first. Two earlier rows of equal vector may also
be multiplied. The product has that same vector, the product root
label and sublanguages of the corresponding \(\odot\) products.

\paragraph{Insertion at \(i\).}
The premise is an earlier row \(\rho\) with idempotent label \(m\)
and \(L_t\subseteq L_t\odot L_t\) at every index. Thus its branches
can be split repeatedly to provide the factors on either side of
an insertion. The new row has the same \(m\) and higher root grades,
a strictly larger \(h_i\) and arbitrary lower root grades. For a
specified regular language \(Z\) of middle \(i\)-branches it satisfies
\[
          L'_t\subseteq L_t\quad(t\ne i),\qquad
          L'_i\subseteq L_i\odot Z\odot L_i .
\]
At high tagged indices each root of a branch in \(Z\) must have the
slot support of \(m\). The side tests are the following.
\begin{itemize}
\item For \(i=1\), for every \(D\in Z\) there must exist an \(h_1\)
making \(D\) a request supported by the list.
\item For \(i>1\) the \emph{join test} concerns every pair consisting
of \(D\in Z\) and a request supported by \(\rho\). In the joined
request the root \(b\) of \(D\) becomes the new root, with \(D\)
intact and grades \(i\) down to \(1\) supplied. The old root \(w\)
is its child by an edge of index \(i-1\). At \(w\) the grades of
indices at least \(i\) and the branches of indices at least \(i-1\)
remain. All lower branches move to \(b\), each with an allowed
transfer. For every input pair the list must support at least one
such joined request.
\end{itemize}

For instance, insertion at \(i=3\) requires the edge
\(b\xrightarrow{\,2\,}w\). The middle branch stays at \(b\).
Branches of indices two and higher stay at \(w\), together with
its grades from index three upwards. Only the level-one branches
move from \(w\) to \(b\), with their transfers. In a realization,
\(b\le_2 w\) supplies exactly the premise for insertion at three.
It also gives \(b\sim_1 w\), so the moved branches can still be
used at \(w\).

The final query asks whether every input tree admits a grading
supported by some row. All grades in these tests range over finite
sets supplied by the rows and their grammars.

In a join, a transfer may erase the old grades on a moved branch.
We therefore encode the input pair and the proposed output on
separate tracks of the joined tree, marking the new edge from
\(b\) to \(w\). On the input track the branches at \(b\) of index
below \(i-1\) belong to the old request at \(w\), with their
original grades. The row \(\rho\) supplies the old root grades.
The other branches at \(b\), apart from the marked edge, belong
to \(D\). Thus the automaton can check \(D\in Z\) and support
of the old request by \(\rho\) on the input track alone.
On the output track it guesses a supported grading, checks that
the retained annotations agree and verifies each transfer against
the input by computing grade maxima and equality flags from the
leaves upwards. Projecting away the output track gives exactly
the pairs admitting a join.
Inclusion of the entire input language in this projection tests
the required universal condition. The other rules use the same
regular operations.

\subsection{Why cyclic side tests are sound}\label{cycles}

Induction on the position of a row would justify the ordinary
premises but would say nothing about a join referring to a later
row. The decrease occurs along the paths of the request. At the
new edge one vertex gives way to two, each carrying a strictly
smaller local request.

\begin{proposition}\label{soundlist}
Every request supported by a list passing the rules is realizable.
\end{proposition}

\begin{proof}
The weight must allow one large entry on a path to be replaced
by two smaller ones. We therefore use multisets, starting with
\(\mathsf{w}_{n+1}=0\). For a \(t\)-request \(R\) with local
higher requests \(R_v\), let
\[
 \mathsf{w}_t(R)=
 \left(
   \max_{\gamma}
    \{\!\{\,\mathsf{w}_{t+1}(R_v):v\in\gamma\,\}\!\},
    \ (\max h_n,\ldots,\max h_{t+1}),\ h_t
 \right).
\]
The paths \(\gamma\) start at the skeleton root and include it.
The middle coordinate uses all occurrences in \(R\). We order the
triples lexicographically, comparing multisets by multiplicity at
the greatest differing entry. This is a well-order. Indeed, a
multiset represents a sum of descending ordinal powers of \(\omega\)
with the order ranks of its entries as exponents. Replacing an
entry by finitely many strictly smaller ones decreases this sum.
Induction on the index shows that transfers cannot increase the
weight. Repeating branches of unchanged shape and grades preserves
both maxima, even if the labels vary, while deleting branches can
only lower them or leave them unchanged.

Suppose some supported \(1\)-request is unrealizable. Among all
such requests of least weight let \(R\) be one supported as early
in the list as possible. Tracing a strict promotion backwards
lowers the weight at the highest changed root index and then at
every lower index, since each path contains the root. Weakening
at the same vector leads to an earlier supporting row. In a
product the two factors have the original weight but occur in
earlier rows, so both have realizations. These multiply because
the output labels are valid.

At an atom, removing the parent of a \(1\)-branch deletes an entry
from every path through it. Whatever grade the side test supplies
at the new root, minimality now gives a realization. Alphabet
inclusion is exactly the condition for attaching it to the atom
at index one. At higher indices the finite tagging test is exhaustive.
Length and letter tests force the erased atom itself, since we can
also test the absence of two distinct positions. By density and
isolation of the erasure, only its finitely many taggings are
possible, and slotwise comparison fixes even the tagging. Hence
all branches can be realized at the same atom.

For insertion, all the powers must come from the \emph{same} word.
Each permitted old branch splits into any positive number of old
factors. Although we need splittings for every exponent, on the
fixed shapes and grades only finitely many distinct factor labelings
occur. We can therefore request all of them as siblings in one
enlarged old request. If it is realized with root \(w\), multiplying
the corresponding witnesses serves each branch above each required
power. All partial products in a splitting are valid. Compactness
and closedness give the same branches at \(w^\omega\) and
\(w^{\omega+1}\).

At \(i=1\) the middle branch of each splitting loses the original
parent and hence is realizable by the side test and minimality.
The flanks and all other branches fit in one old request with the
power demands. Duplication leaves the maxima unchanged, and the
smaller old grade gives a realization at some \(w\). The new root
is \(w^{\omega+1}\). For each middle root \(b\), the automatic
comparison \(b\le_0 w\) permits insertion by \eqref{ins} between
the two branches above \(w^\omega\), on erasures in the tagged
case. All other branches are available at \(w^{\omega+1}\).

For \(i>1\) let \(t\) be the number of requested \(i\)-branches
at the root. If \(t=0\), tracing the grade change backwards
reduces to the earlier row. Otherwise we need one block per
branch, since the middle roots may differ. For branch
\(a\in\{1,\ldots,t\}\) repeated splitting gives a factorization over
\[
               L_i^{\odot a}\odot Z\odot L_i^{\odot(t-a+1)} .
\]
The two factors adjacent to the middle are its flanks in block
\(a\). Each other block gets one old factor. Every branch of any
other index likewise splits across \(t\) old factors.

In a given block the old factors, with the repetitions needed for
powers, form the old request for the join with the designated
middle. If \(\alpha\) is the local \(i\)-weight of the original
root, the change on an \((i-1)\)-path is
\[
   \{\!\{\alpha\}\!\}\ \longmapsto\
   \{\!\{\beta,\gamma\}\!\},\qquad
   \beta<\alpha,\quad\gamma<\alpha .
\]
Indeed, at \(b\) every path of the designated branch has lost its
parent, so its local weight \(\beta\) falls regardless of the new
grade. At \(w\) the copies do not increase maxima and \(h_i\) has
fallen, giving the strict inequality for \(\gamma\).

Each maximal \((i-1)\)-path begins with \(b,w\). Deleting \(b\)
and identifying each power copy with its original yields an original
\((i-1)\)-path with all other entries unchanged. Thus each joined
multiset lies strictly below the original maximum, as does their
finite maximum. At every lower index the root entry strictly
decreases and the transferred entries weakly decrease. The entire
joined request therefore has smaller weight.

Minimality gives a realization, with \(b,w\) now also denoting the
words at the two roots. Since \(b\le_{i-1}w\), agreement at all
lower indices makes the moved branches available at \(w\) as well.
At the block root \(w^{\omega+1}\), \eqref{ins} supplies the designated
branch with middle \(b\) and powered flanks. The other factors work
at this same root by the power construction. Concatenating the
blocks in order gives root label \(m^t=m\) and the prescribed
valid products at all other vertices, contradicting the choice
of \(R\).
\end{proof}

\section{Enlargement with a bound independent of the first monoid}\label{enlarge}

To prove existence of lists, we need to control the new demands that
can appear at limits of products. The first monoid below records
information already constructed at higher indices. The bound must
remain valid when this monoid changes.

Let \(B\) be a finite monoid and \(D\) a finite compatibly ordered
monoid. On the compact finite sort of \sect{slots} we consider a
map \(P\) into \(D\), multiplicative on valid products, such that
each condition \(d\le P(x)\) is closed in \(x\). For a compact
family \(F\) of pairs \((x,b)\) let \(R_0\) be generated by
\((x,b,P(x))\), \((x,b)\in F\), under valid nonempty products, limits
and decreases in \(D\). The same operations generate \(R_{t+1}\)
from \(R_t\) together with the enlargements
\begin{equation}\label{boost}
       (p,b,E P(p) E)\qquad
       \text{for each idempotent }(p,b,E)\in R_t .
\end{equation}
Idempotence includes the word coordinate. Throughout,
\((x,b,E)\in R_t\) implies \(E\le P(x)\), by multiplicativity,
closed upper conditions and \(P(p)^2=P(p)\) at an idempotent.

For a small example, let \(B\) be trivial and take \(D=\{0,1\}\)
with \(0<1\) and maximum as product. On the one-slot space put
\(P(x)=0\) for ordinary finite words and \(P(x)=1\) otherwise.
This is multiplicative, since every cut of an ordinary finite
word lifts to the constant sequence of that word, which has only
finitely many cuts. The upper condition \(P(x)=1\) is closed by
isolation of ordinary words. If \(F\) consists of the single letter
\(a\) (suppressing the trivial coordinate), then \(R_0\)
contains \((a^\omega,0)\) by passage to the limit. Yet
\(P(a^\omega)=1\), since no finite word is the limit of the
strictly growing powers \(a^{d!}\). Formula~\eqref{boost} supplies
the missing value at the next stage. As the color rises from
\(0\) to \(1\), its principal ideal shrinks from \(D\) to \(\{1\}\).

For an ideal \(I\) of \(D\), let \(\lambda(I)\) be the maximum number
of distinct principal two-sided ideals in a chain contained in \(I\),
with \(\lambda(\varnothing)=0\).

\begin{lemma}[Finite enlargement]\label{bound}
If \((x,b)\) belongs to the closure of the valid nonempty products
of \(F\), then \((x,b,P(x))\in R_{\lambda(D)}\). The conclusion
still holds if decreases in a compatibly ordered \(B\) are allowed
on both sides.
\end{lemma}

\subsection{Two precisions}

Two kinds of approximation enter the proof. A witness for a
product need only be close to it, whereas an upper bound for \(P\)
must hold throughout a neighborhood. Let \(\equiv_N\) be nested
finite congruences forming a neighborhood base and recording slot
support in the tagged case. A block \(x\) is \emph{certified} by
\((b,E)\) at stage \(t\), precision \(N\) and threshold \(L\), if
\[
 \begin{array}{c|l}
 N & \text{some }v\equiv_N x\text{ has }(v,b,E)\in R_t,\\
 L & \text{every }w\equiv_L x\text{ satisfies }P(w)\le E .
 \end{array}
\]
At a long product we may have to weaken the approximation to the
witness while shrinking the neighborhood on which the upper bound
holds. Three consequences of compactness let us vary the two
precisions separately.

\begin{enumerate}
\item\label{arity} For a given threshold and bounded arity there
is a uniform finer threshold such that every sufficiently close product
can be cut into correspondingly close factors. Indeed the finitely
many products of clopen classes are clopen. Recording support preserves
validity.
\item\label{initial} For each \(N\) all members of \(F\) have
stage-zero certificates at precision \(N\), with their given first
color and a common threshold. Otherwise a sequence of failures
with thresholds tending to infinity has a subsequence converging
to some \((p,b)\in F\). Near \(p\), all
\(P\)-values are at most \(P(p)\), by finiteness and the closed
upper conditions. The witness \((p,b,P(p))\) now works for all late
members, a contradiction.
\item\label{idem} For \(t,N\) there is \(d\ge N\) with the following
property. Suppose \(x^2\equiv_d x\), \(v\equiv_d x\),
\((v,b,E)\in R_t\), and \((b,E)\) is idempotent. There exists an
idempotent \(p\equiv_N x\) with \((p,b,E)\in R_t\) and
\(P(w)\le P(p)\) throughout the \(d\)-class of \(x\).
Indeed, failures for increasing \(d\) would have a subsequence
with fixed colors and a common limit of \(v,x\). This limit is
idempotent, lies in the closed stage with those colors and works
for all late terms by the same neighborhood argument.
\end{enumerate}

\subsection{A bounded-height factorization}\label{forest}

We give the form of Simon's factorization forest theorem~\cite{Simon}
that we need. For a nonempty sequence in a finite monoid of size
\(m\), a tree of height at most \(m(3m^2+2)\) suffices, with the
sequence as leaves in order. Each internal node is binary or has
children all of the same idempotent value. Height counts edges.

We first record a consequence of finiteness. If \(s=at\) and
\(s,t\) generate the same two-sided ideal, then \(t=bsc\) for
some \(b,c\), whence \(t=(ba)^d t c^d\) for every positive \(d\).
For \(d\) with \((ba)^d\) idempotent, multiplication on the left
by this power leaves the right side fixed. Hence \(t=(ba)^d t\)
is a left multiple of \(s\), so \(s,t\) have the same principal
left ideal. The dual assertion holds for right ideals.

Let \(s\) be the total product. Successively removing shortest
nonempty initial blocks in its two-sided ideal class gives at least
one block and possibly a remainder. Each block without its last
letter and the remainder, when nonempty, generate strictly larger
principal ideals. They can therefore be treated inductively before
the last letters are reattached. Every interval of complete blocks
generates the ideal of \(s\), since it contains a complete block
and is a factor of \(s\). Each internal boundary of the sequence of
complete blocks receives the color \((P,Q)\) of its prefix and
suffix products within that sequence.

An interval of value \(t\) between two equal colors satisfies
\(Pt=P,\ tQ=Q\). The one-sided assertions give \(t=xP=Qy\).
It follows that \(t^2=t\), and any other interval \(t'\) at this
color gives the same value since \(t't\) equals both \(t'\) and \(t\).
Splitting an interval at all occurrences of one internal color
leaves pieces with one fewer available color. After recursion, the
middle pieces, if several, form a homogeneous node. Two binary nodes
suffice to attach the ends. With at most \(m^2\) colors this costs
at most \(3m^2\) levels, plus one each for the last letters and the
remainder. Induction on the number of principal ideals above or
equal to that of \(s\) proves the bound.

\subsection{Induction on a two-sided ideal}

The forest bounds how often we must refine a threshold, even
for an arbitrarily long product. Its height may depend on \(B\).
A new stage, however, is needed only when correcting an idempotent
color forces a strict decrease of its principal ideal in \(D\).
This second count is independent of \(B\).

\begin{proof}[Proof of Lemma~\ref{bound}]
We prove a uniform assertion for each two-sided ideal \(I\) of \(D\).
Given \(t,N\), there is an input precision \(d\ge N\) such that
for every \(L\ge d\) there is a common output threshold \(L^*\ge L\)
with the following property. Every valid nonempty product of blocks
certified at \((t,d,L)\) with second colors in \(I\) is certified
at \((t+\lambda(I),N,L^*)\) with the product first color.

The first color is prescribed, but the second may change. The
precision \(d\) must be fixed before the threshold \(L\) is given,
\[
   \forall t,N\quad \exists d\ge N\quad
   \forall L\ge d\quad \exists L^*\ge L .
\]
Even after \(d\) and \(L^*\) are fixed, the product can have
arbitrary length.

The assertion is vacuous for the empty ideal. For nonempty \(I\),
removing its maximal principal-ideal classes leaves an ideal \(I'\)
with \(\lambda(I')\le\lambda(I)-1\). Since correcting an idempotent
may cost precision, we work backwards from the precision needed
\emph{after} the correction. Induction on \(I'\) at \(t+1,N\)
gives the input precision \(N_1\), and item~\ref{idem} at \(t,N_1\)
then supplies \(d\ge N_1\).

The factorization of \sect{forest} is applied to the sequence over
\[
       B\times D\times
        (\text{ambient word quotient at precision }d).
\]
A subtree is \emph{unchanged} if it still supplies one stage-\(t\)
block certified at precision \(d\) with its original product colors.
Two unchanged children of a binary node combine by item~\ref{arity}.
At a homogeneous node we treat each maximal run of unchanged
children together. A run of length one or two needs no correction.
For a longer run with common idempotent pair \((b,E)\), the point
of separating the two end children in \(x=a z c\) is that \(z\)
still contains a child. Thus \(z\equiv_d x\), independently of
the length of the run. Item~\ref{arity} gives a uniformly finer
threshold class throughout which \(x'=a'z'c'\) can be split with
\[
                   P(a'),P(c')\le E,\qquad z'\equiv_d x .
\]
If \(P(x')\le E\) throughout this class, the product of the
witnesses certifies the unchanged run.

Suppose instead that some \(P(x')\) escapes this bound. The same
product of witnesses has colors \((b,E)\) and is \(d\)-equivalent
to \(x\). Since the common value at the homogeneous node is also
idempotent in the word quotient, \(x^2\equiv_d x\).

\begin{samepage}
Item~\ref{idem} now gives an idempotent \(p\) with \((p,b,E)\in R_t\).
The enlargement \eqref{boost} certifies the run at stage \(t+1\)
and precision \(N_1\) with the corrected color \(G\),
\[
          p\equiv_{N_1}x,\qquad (p,b,G)\in R_{t+1},\qquad G=E P(p) E .
\]
Indeed, \(z'\equiv_d x\) gives \(P(z')\le P(p)\), so
\(P(x')=P(a')P(z')P(c')\le G\) throughout the finer class.
\par
\end{samepage}
The correction increases the color while strictly decreasing its
principal ideal,
\[
                    E<G,\qquad DGD\subsetneq DED .
\]
Indeed, \(E\le P(p)\) and \(E^3=E\) give \(E\le G\), with strictness
forced by the value that escaped \(E\). Also \(G=EGE\). If the
ideals were equal, sandwiching a factorization of \(E\) through
\(G\) by \(E\) would make \(G\) a unit of the finite local monoid
\(EDE\). A unit above the identity equals it by taking successive
powers. Hence \(G\in I'\).

The partitions made in the children persist. At height \(a\),
if any replacement has occurred, each initial and final string of
unchanged blocks has length at most \(a\) and each interior one
has length at most \(2a\). Indeed an end gains at most one processed
run. Across a boundary two end strings can meet with at most one
processed run between them. At a binary node with a partitioned
child there is at most one unchanged child. The thresholds increase
uniformly once per height because even a long run used just three
factors. The height may depend on \(B\) and \(d\). Only passage
to \(I'\) consumes a stage, which explains why the stage bound
has no such dependence.

If the root is unchanged we are done. Otherwise, at the common
height bound \(a\), each remaining unchanged string can be absorbed
into a neighboring replacement, at most \(4a+1\) blocks per group.
One more use of item~\ref{arity} certifies these groups at \(t+1,N_1\)
with second colors in \(I'\). The induction on \(I'\) now applies
at the resulting common threshold, proving the uniform assertion.

For \(I=D,\ t=0\), item~\ref{initial} gives certificates at the
required input precision. A pair \((x,b)\) in the closed products
of \(F\) admits a finite product approximation at the output threshold
with first color \(b\). Its certificate dominates \(P(x)\), so we
may decrease to \(P(x)\). As \(N\) tends to infinity the witnesses
converge to \(x\), and closedness gives the claimed triple. If
decreases in \(B\) are allowed, compatibility pushes them to the
end. Finiteness gives a fixed dominating color along a convergent
subsequence, and downward closure gives the result.
\end{proof}

\section{Bounded templates and truth at a grade}\label{grids}

Along a path of comparisons, successive vertices can stay in the
same class even if their labels require different representatives.
We can record all their requirements at one vertex of a smaller
tree. More generally, a \emph{template} is a bounded tree to
which an entire branch skeleton may map. Bounds on template
sizes and on grades form a grid. We distinguish what a word can
realize from what a row on this grid may assert.
\[
 \begin{array}{l@{\qquad}l}
 H(x)&\text{full ungraded profile of the word, independent of the grid}\\
 E\in D_i&\text{downset of bounded templates at index }i\\
 L(E)&\text{graded branches permitted by those templates}\\
 \Pi_i(x)&\text{all templates witnessed above }x\text{ using true higher colors}\\
 (a,E,t)&\text{a color recording higher data }a\text{ and permissions at grade }t
 \end{array}
\]
Truth of \((a,E,t)\) at \(x\) will imply \(E\subseteq\Pi_i(x)\).
At small grades that inclusion can be all we know.

\subsection{Grids and the product of templates}

A grid specifies widths \(K_i\ge1\) and grade caps \(G_i\ge0\)
for \(1\le i\le n\). Let \(C_{n+1}=M\), using the finite labels
of the current problem, ordered by equality. The remaining
finite sets are defined in descending order of the index.
\begin{itemize}
\item An \(i\)-template is a rooted tree of at most \(K_i\) vertices,
each marked by a nonempty set of \(C_{i+1}\) colors with valid root
labels. Under the weak maps of \sect{wqo}, every marked color
must be dominated by some color at its image.
\item \(D_i\) is the set of downsets of these templates, ordered by
inclusion. An \(i\)-color in \(C_i\) is a triple \((a,E,h)\) with
\(a\in C_{i+1}\), \(E\in D_i\) and \(0\le h\le G_i\).
Colors with equal grade vectors are ordered by domination of \(a\)
and inclusion of \(E\). Different vectors are incomparable.
The root label is inherited from \(a\).
\end{itemize}
At each fixed vector the color product is componentwise, multiplying
the root labels in \(M\). Invalid root products may be kept in this
ambient monoid with their remaining coordinates. They will never be
true colors or template markings.

A template belongs to \(EF\) in \(D_i\) if two templates from
\(E,F\) on precisely its shape witness every marking. At each
vertex each indicated color must be dominated by a valid product
of two colors there with the same vector. Different indicated
colors may use different pairs. Only the products used to cover
markings have to be valid. The rule gives a downset,
since one may pull both witnessing templates back along a weak map.
Equivalently it gives the downward closure of the products on equal
shapes. The analogous test with three factors proves associativity.
One groups the selected triples at each vertex into pairs and a
remaining factor, using monotonicity and validity of every partial
product of a valid total label.

The unit is generated by the single vertex marked by the units of
all higher vectors. A fixed-vector unit has the empty-word label
and the template units as its other coordinates. Indeed a weak map
to that one vertex permits the same unit at every occurrence, and
any marking it dominates can only decrease a product. This proves
the unit claim recursively. The ambient monoid at a fixed vector is
therefore \(M\times D_n\times\cdots\times D_i\).

\subsection{Permissions and changes of grid}\label{restrictions}

At \(n+1\) support means matching the label. A color \((a,E,h)\)
supports an \(i\)-request if \(a\) supports its root's local higher
request, its grade is \(h\), and each \(i\)-branch is permitted by
\(E\). Permission means a weak map of the branch skeleton into a
template of \(E\), with a supporting higher color chosen at the image
of each occurrence. The resulting language \(L(E)\) is regular.
An automaton guesses a template, vertex and color, stays or descends
on \(i\)-edges, and uses the higher permissions for higher edges.
Domination preserves support. The exact-shape product gives
\begin{equation}\label{permprod}
                     L(EF)\subseteq L(E)\odot L(F).
\end{equation}
Indeed the weak map can be kept fixed while each occurrence uses
its own dominating product, recursively splitting its higher request.
The same inclusion holds for support by whole colors.

When we enlarge a grid, a small template lifts by lifting its
markings recursively, and a downset lifts to the downset generated
by the resulting templates. In the other direction a small template
belongs to the restriction of a large downset exactly when its lift
belongs to that downset. Both operations act componentwise on colors
whose outer grade vectors are retained. On these slices, lift
\(\iota\) and restriction \(\pi\) satisfy
\[
           \pi\iota=\Id,\qquad \iota c\le d
                            \ \Longleftrightarrow\ c\le\pi d .
\]
Both assertions follow by induction, since comparison at a vertex
reduces to comparison of higher colors and comparison of a generated
downset reduces to checking its generators. The same description
shows that lifts compose.

Restriction preserves products. On the lifted test shape, pairs
covering the indicated lifted markings have vectors in range.
Their restrictions witness the small product by the higher product
identity. Conversely the lifts of small witness pairs suffice,
since for higher colors \(a,b\) with matching vectors,
\(\pi(\iota a\,\iota b)=ab\), hence
\(\iota(ab)\le\iota a\,\iota b\) by the displayed equivalence.
These pairs cover the lifted markings. The same argument with units
gives preservation of the unit.

A finite description writes each downset by finitely many generators,
recursively. Comparisons of descriptions are independent of the
grid in which they fit. A description supporting a request can be
pruned to use only grades occurring in that request. The image
of each branch skeleton forms a tree under nearest selected
ancestors, since the image of the root is an ancestor of every
image vertex. At each vertex we need only the chosen colors,
recursively pruned for their occurrences. Width never increases.

\subsection{Truth and splitting}\label{truth}

The factorization of profiles in \eqref{profileproduct} has a
counterpart for colors. If a color is true at \(xy\), we need a
product of true colors at \(x,y\) dominating it, with the grade
vector unchanged. We construct the true colors in descending order
of the index, proving this splitting property at each step. At
a fixed vector (a \emph{slice}), truth is closed under limits,
valid products and decreases.

At \(n+1\) truth is the label graph, generated from \(1\) and the
letters by closed valid products. At index \(i\) we may therefore
assume that the true \(C_{i+1}\)-colors split and that, in each
slice, their relation with the words is generated with decreases
by a compact family \(F\). An \(i\)-template belongs to
\(\Pi_i(x)\in D_i\) when its vertices admit an increasing assignment
of \(\sim_i\) classes starting above the class of \(x\), with each
marked color true at some representative of the assigned class.
At one vertex different markings may use different representatives.
This defines a downset with closed membership conditions by compact
projection. For valid products we have
\begin{equation}\label{pimult}
                    \Pi_i(xy)=\Pi_i(x)\Pi_i(y).
\end{equation}

From right to left, the pairs covering the markings on the exact
test shape give representatives by multiplication. At low tagged
indices all the valid products at a vertex have the same erased class
and the order holds on erasures. At high indices compatibility holds
slotwise. An invalid unused pair creates no ambiguity in either case.

The other direction requires a common pair of classes for \emph{all}
markings at one vertex. Their representatives need not admit a
simultaneous cut. Instead we cycle indefinitely through one chosen
representative per marking. The starting cut has product below the
assigned class, initially \(x\cdot y\). Each visit lifts the current
cut to the next representative and splits its true higher color.
We can continue because the representatives are equivalent. On
each side the resulting words form an increasing sequence at \(i\).

For each marking its visits have a subsequence with constant factor
colors and convergent cuts. The limiting colors are true by closedness.
Each truth coordinate along either increasing sequence eventually
stabilizes, so all the limits on that side have the same class.
There is no need for simultaneous stabilization of all coordinates.
The two sets of limiting colors now mark the vertex. Any limiting
cut can be passed independently to each child since its product
belongs to the parent's class. The two resulting templates witness
\eqref{pimult}.

We can therefore use \sect{enlarge} at each higher vector, with
\(B\) the fixed-vector higher monoid, \(D=D_i\), \(P=\Pi_i\) and
generators \(F\) as above, allowing decreases in \(B\). We define
\[
             (a,E,t)\text{ true at }x
           \quad\Longleftrightarrow\quad (x,a,E)\in R_t
                   \qquad (0\le t\le G_i).
\]
At \(t=0\) the new generators are the higher generators with any
\(E\subseteq\Pi_i(x)\). At \(t+1\) they consist of the preceding
stage and its enlargements \eqref{boost}, with decreases. The
families are compact, since the condition on a decreased new
coordinate is a finite union of closed inclusions in \(\Pi_i(p)\).
All true colors have true higher projections, the correct label and
\(E\subseteq\Pi_i(x)\). Since \(\lambda(D_i)\le |D_i|\),
Lemma~\ref{bound} gives, for every true higher color \(a\) at \(x\),
\begin{equation}\label{full}
       (a,\Pi_i(x),t)\text{ is true at }x
                       \qquad\text{if } |D_i|\le t\le G_i .
\end{equation}
A grid is \emph{sufficient} if \(G_i\ge |D_i|\) at every index.
Since \(D_i\) uses only higher caps, the caps can be chosen in
descending order starting at \(n\).

\paragraph{Splitting at every vector.}
We keep \(i\) fixed and prove splitting for the true \(C_i\)-colors.
It suffices to split the generators. In a product, comparison of
the given cut with the successive boundaries leaves at most one
factor to split. The other factors multiply on their respective
sides. A cut of a limit lifts along approximants, so finiteness
of the colors and closedness of truth give the limiting split.
A decrease preserves any dominating split.

In the all-zero slice a generator is an atom with coordinates
below their full \(\Pi\) values. One factor of any cut is \(1\),
so the full coordinates on the two factors suffice by \eqref{pimult}.
In any other slice let
\[
             s=\min\{r:i\le r\le n,\ h_r>0\}.
\]
Below \(s\) the grade-zero rule simply attaches coordinates bounded
by \(\Pi_r\) at the same word. Thus, up to decreases, the generator
comes from a true \(C_s\)-color at grade \(h_s-1\), either retained
at grade \(h_s\) or enlarged there by \eqref{boost}.

For a retained color we already have the split at grade \(h_s-1\).
If \(s>i\), it is part of the splitting theorem for higher colors.
If \(s=i\), it follows by induction on the grade at the current
index. On both factors the retention rule advances the root grade
at \(s\) by one, leaving the grades inside the templates unchanged.
For \(i\le r<s\) the grade-zero rule then attaches the full
\(\Pi_r\) coordinates to each factor. By \eqref{pimult} their
products dominate all the required lower coordinates.

For an enlargement at \(p^2=p\), let \(e\) denote the old idempotent
color retained at the new vector with these full lower coordinates,
and \(f\) its enlargement with the same lower coordinates. Then
\[
                            ef=fe=f .
\]
At \(s\) this follows from the two outside factors in \eqref{boost},
and below \(s\) from idempotence of \(\Pi_r(p)\) by \eqref{pimult}.
Given \(p=xy\), comparison with the cut \(p\cdot p\) gives \(x=pz\)
or \(y=zp\), hence \(px=x\) or \(yp=y\). In the first case we
multiply the left factor of the split of \(e\) on the left by
\(f\), and in the second we multiply the right factor on the right
by \(f\). The words remain \(x,y\), while the product of the true
colors now dominates \(f\) by absorption. This completes the step
at \(i\), supplying the splitting used to prove \eqref{pimult} at
the next lower index.

\paragraph{Coherence.}
Restriction maps truth \emph{onto} truth at each retained vector,
even on insufficient grids. We prove this simultaneously for true
colors and for their specified generating families, descending on
the index and, at each index, ascending on the stage. The label
case is immediate.

First suppose the higher relations and generators project onto
their smaller counterparts at the same word. Whenever a small
color \(c\) has a true preimage \(d\), its least lift \(\iota c\)
is true too, since \(\iota c\le d\). Thus the same representatives
witness a small template and its lift in the respective full profiles.
In particular, for a grid \(\mathcal G\) and an enlargement
\(\mathcal G'\), we have
\(\pi(\Pi_i^{\mathcal G'}(x))=\Pi_i^{\mathcal G}(x)\).
At stage zero a preimage of the higher generator together with the
least lift of the last coordinate now suffices.

Surjectivity on generators passes to closed generation.
Restriction preserves products, and the image of the large true
relation is closed by compactness. It is also downward closed, since a
decrease below a projected color lifts below the original color
by the lift-restriction equivalence. Thus the image contains the
small generated relation. Conversely, the preimage of the small
relation is closed under the generating operations and contains
the large generators, giving the other inclusion.

At a successor stage the previous true relation already
projects onto the smaller one. In \eqref{boost}, projection takes
an idempotent to an idempotent. For the converse an arbitrary true
preimage of the old idempotent at \(p\) need not be idempotent.
Its factorial power is true at the same word because \(p^2=p\),
and has the same projection because the projected color was
idempotent. Its enlargement now projects to the desired enlargement.
This proves the induction, including decreases of the new generators.
In particular truth of a finite description is independent of the
grid in which it fits.

\section{Removing dependence on the widths}\label{uniform}

The condition \(G_i\ge |D_i|\) in \eqref{full} makes each cap
depend on template widths. If choosing a width required knowing
the lower grades, we would have a circular dependence. We first
bound the grade needed at one word uniformly in the widths, then
transfer requests from nearby words without increasing width.

\subsection{Descriptions at bounded grades}\label{persist}

A raw description is a finite description as in \sect{restrictions}
with no width limits. For fixed finite bounds on all grades these
descriptions form a wqo by repeated application of \sect{wqo}.
We also need their downsets to form a wqo under inclusion. The
extra assertion requires some care for weakly mapped trees, where
a downset may include trees of arbitrarily large height.

Suppose \(X\) and its downsets are wqo, and likewise for \(Y\).
A downset in \(X\times Y\) is a finite union of rectangles of
downsets. Indeed avoidance of each generator of its forbidden
upset asks for failure in at least one coordinate. Distributing
the finite choices gives the rectangles. Disjoint finite sums are
immediate. A downset of finite sets over \(X\), with the domination
order, is a finite union of families of finite subsets of a downset
of \(X\). Each forbidden finite set requires missing the upward
cone of at least one of its members. The same argument applies to
nonempty subsets.
The finite-set result of \sect{wqo} then gives the required order
property in each case.

For weakly mapped \(X\)-trees we show that a downset can be described
by finitely many trees marked by downsets of \(X\). The finitely
many rooted subtrees of the forbidden generators provide a list
of tests. A vertex of an allowed tree has as its state the subset
of tests mapping somewhere into its subtree. The occurring states,
ordered by reverse inclusion, form a finite ordered set. Marking
each state by the downward closure of the labels at its occurrences
makes the state map increasing on every allowed tree, with each
label in its indicated downset.

Conversely, if a listed tree maps into this order with root at
state \(s\), then it belongs to the subset \(s\). Indeed, \(s\)
has an occurrence whose root label dominates the required one.
By induction each child subtree belongs to its image state and
hence to \(s\) by reverse inclusion. The children can therefore
map independently into the subtree at the chosen occurrence.
Thus no forbidden tree maps into the order. Unfolding it into
trees of strict chains, with equal-state steps staying at the
same vertex, gives the promised finite description. Domination
of descriptions implies inclusion of their languages, so the
tree and finite-set arguments of \sect{wqo} apply recursively to
templates and colors, restricting markings to valid labels.

It follows that for every \(u\) there is a neighborhood on which
every true description respecting fixed grade bounds is true also
at \(u\), simultaneously over \emph{all} widths. Indeed the false
descriptions at \(u\) form an upset by downward closure and coherence.
Closedness of truth in a fitting grid excludes each of its finitely
many generators on a neighborhood of \(u\). By pruning, this works
for supported requests as well. A request is \emph{supported at}
a word if a color true there supports it.

\subsection{A bound at one word}\label{oneword}

We seek a bound at a fixed word \(u\) and index \(i\), given
bounds \(\beta\) on every occurrence of a higher grade. With
higher caps \(\beta\) we can vary the widths and take the inverse
limit of the \(D_i\). The result is the monoid \(D\) of downsets
of raw \(i\)-templates, since coherence lets us test each finite
description in any grid in which it fits. Thus \(D\) is compact
with coordinatewise product and is wqo under inclusion. The
profiles \(\Pi_i\) give a multiplicative map \(P\) into \(D\)
with closed upper conditions, by \eqref{pimult} and intersection
of the finite conditions.

We only need to detect when a value contains \(P(u)\). The
following preorder on \(a,b\in D\) tests this condition in every
multiplicative context and gives a finite ordered quotient
\(\phi:D\to Q\),
\[
   a\preceq b
   \quad\Longleftrightarrow\quad
   \forall x,y\in D\quad
        \bigl(xay\supseteq P(u)\ \Longrightarrow\ xby\supseteq P(u)\bigr).
\]
This coarsens inclusion and is compatible with multiplication.
The triples \((x,a,y)\) satisfying \(xay\supseteq P(u)\) form a
finitely generated upset of \(D^3\). Which middle coordinates of
its generators are dominated by \(a\) suffices to decide the test
in every context. Thus mutual implication gives a finite quotient,
and the identity context gives
\begin{equation}\label{detect}
                    \phi(s)\ge\phi(P(u))
                    \quad\Longrightarrow\quad s\supseteq P(u).
\end{equation}
The limit argument below uses just closedness of the upper
conditions on \(\phi\). Each is a finite union of principal upsets
of \(D\), closed by coordinatewise inclusion. The same holds after
composition with \(P\). We need no continuity of \(\phi\).

For a fixed grid with higher caps \(\beta\), we apply
Lemma~\ref{bound} to \(\phi P\), keeping the actual higher monoid
and its generators. To recover information in the grid, let
\(\pi:D\to D_i\) be its projection. We claim that each auxiliary
triple \((x,a,q)\) at stage \(t\) admits a witness \(s\in D\) with
\[
                  q\le\phi(s),\qquad (x,a,\pi s)\in R_t
\]
in the actual construction. For the initial generators we may
take \(s=P(x)\), since \(\pi P(x)=\Pi_i(x)\). At a limit of
products the full value \(P(x)\) need no longer be available,
as the example in \sect{enlarge} illustrates. Instead we pass
to a limit of the witnesses. The triples admitting a witness
form a closed set by compact projection, since \(R_t\) is closed
and \(q\le\phi(s)\) is a closed condition. They are also stable
under valid products and decreases, so the assertion extends from
the generators to the relation they generate.

For the enlargement of an idempotent triple \((p,a,q)\) we need
an idempotent witness. Since \(q^2=q\), a witness \(s\) satisfies
\(q\le\phi(s^{d!})\) for every \(d\), whence \(q\le\phi(s^\omega)\)
by closedness. The projected powers remain available at \(p\)
since \(a^2=a,\ p^2=p\), and \(R_t\) contains their limit.
Denoting the resulting idempotent witness again by \(s\), the
product \(sP(p)s\) projects to
\(\pi(s)\Pi_i(p)\pi(s)\) and its image dominates
\(q\phi(P(p))q\) by monotonicity. This lifts \eqref{boost}
without interchanging \(\phi\) and a limit, proving the claim
by induction.

At stage \(H=\lambda(Q)\) the auxiliary construction gives
\(\phi(P(u))\) for every true higher color at \(u\).
By \eqref{detect} the witness dominates \(P(u)\), so a decrease
attaches the full grid profile. For fixed \(i,u,\beta\), the
bound \(H\) is independent of the higher monoid, the vector
and the widths.

In particular, in any sufficient grid, suppose a supported local
higher request at \(u\) and branches permitted by \(\Pi_i(u)\)
respect the higher bounds \(\beta\). The combined \(i\)-request
is supported at grade \(\min(H,G_i)\) and every larger allowed
grade. When \(G_i<H\), sufficiency of the grid gives this directly
by \eqref{full}. Otherwise we prune the supporting descriptions
to the grades actually used. They now fit the grid with higher
caps \(\beta\) and the same widths. There the bound \(H\) applies,
and after decreasing to the pruned descriptions we can return to
the original grid by coherence. If the caps are incomparable, a
common enlargement serves for both comparisons. The cap at \(i\)
only determines which stages at that index are retained.

\subsection{Compact representatives and transfer}\label{transfer}

A finite subcover could supply representatives for individual
points. A tree asks more of them. The new labels must increase
along every branch, and all must remain above a prescribed point
even when the original root moves slightly.

\begin{lemma}[Compact representatives]\label{compactrep}
Let \(X_0\) be a compact metrizable partially ordered space with
closed order, and let \(O_x\) be an open neighborhood of each \(x\).
For each \(p\) there are a neighborhood \(V\) of \(p\) and a finite
set \(F\) above \(p\) such that any finite increasing tree of points
starting in \(V\) can be relabeled increasingly in \(F\), sending
each occurrence of \(x\) to some \(y\) with \(x\in O_y\).
\end{lemma}

\begin{proof}
Suppose that some points admit no such representatives, and call
these points bad. Every nonempty chain of bad points has a bad
upper bound. Indeed, compactness gives a point in the closures
of all final segments, and the closed order makes it an upper
bound. If it admitted representatives, its witnessing neighborhood
would contain a chain member. The same representatives would work
there, since they lie above the upper bound. We may therefore
choose a maximal bad point \(p\).

The upper cone of \(p\) is covered by \(O_p\) and witnessing
neighborhoods of points strictly above \(p\). A finite
subcover, to which we add \(O_p\) if necessary, contains the entire
upper cone of every point sufficiently near \(p\). Indeed the
exceptional set is the projection of the compact set of ordered
pairs whose second member is outside the union. For a tree starting
in such a neighborhood inside \(O_p\), we assign \(p\) until
the first exit from \(O_p\) on each path. Each exit belongs to a
selected neighborhood whose representatives work for the entire
subtree there. All these representatives lie above \(p\), so
their finite union together with \(p\) works at \(p\), a contradiction.
\end{proof}

To use the lemma on a comparison quotient \(\rho:W\to X_0\)
(or on the tagged space), suppose each word can receive specified
demands from some open neighborhood of itself. Finitely many such
neighborhoods centered at members of a class \(c\) cover that class.
For their union \(U\) we set
\[
                  O_c=X_0\mathbin{\backslash}\rho(U^{\mathrm c}).
\]
This is an open neighborhood of \(c\) and every representative of
every class in \(O_c\) lies in \(U\). We may maximize the bounds at
the finitely many receiving members. Distinct occurrences at one
vertex may use different representatives of the same new class.

\begin{samepage}
\begin{lemma}[Transfer of grades]\label{transferlemma}
Fix \(u\), \(i\), a cutoff \(i-1\le r\le n\), and bounds on all
occurrences of grades strictly above \(r\). There are a neighborhood
of \(u\) and a finite bound \(B\), independent of the sufficient
grid, with the following property. Every \(i\)-request supported
in that neighborhood and respecting the bounds admits a transfer
supported at \(u\) in the same grid. It keeps all grades above \(r\)
unchanged and all its grades are at most \(B\).
\end{lemma}
\end{samepage}

\begin{proof}
The transfer rule allows us to reset the root grade as soon as
a higher maximum drops. We look for the highest index at which
such a drop can be forced. The proof is by downward induction
on \(i\). At \(n+1\) the label is continuous, and for \(r=i-1\)
bounded-grade persistence in \sect{persist} suffices.

Suppose the assertion holds at \(i+1\). With \(r\ge i\) it also
transfers \(i\)-branches from \(L(\Pi_i(v))\), for \(v\) near \(u\),
into \(L(\Pi_i(u))\). Indeed, a witnessing template has an increasing
assignment of actual classes. With \([v]\) adjoined as a temporary
root, Lemma~\ref{compactrep} at \([u]\) applies to the class
neighborhoods given by the higher assertion. For each occurrence,
induction transfers its higher request to a representative of the
new class. Marking each vertex by the resulting true colors and
pruning unused vertices gives a template satisfied above \(u\)
of no greater width. Each higher transfer preserves all grades
above \(r\). Since the receiving classes and their representatives
come from fixed finite sets, the bounds are uniform in the
number of occurrences.

For \(r>i\) we consider the cutoffs \(k=r,r-1,\ldots,i+1\) in that
order.
When we reach \(k\), the grades above it already have bounds.
The higher assertion at the root and the branch transfer for all
\(i\)-branches, both with cutoff \(k\), give a common output bound
\(b\). If the input maximum at \(k\) exceeds \(b\), these transfers
strictly decrease the vector of higher maxima, since the entries
above \(k\) stay fixed. We may thus reset the root grade at \(i\)
and combine the resulting requests at \(u\) by \sect{oneword}
with higher bounds \(b\). Otherwise the original data already
satisfy the bound at \(k\) and we can proceed to the next cutoff
without changing them.

If we reach \(i\), all higher grades are bounded and the transfers
at cutoff \(i\) preserve them. When \(h_i\) exceeds the bound \(H\)
of \sect{oneword}, the requests combine at \(H\), which fits because
\(h_i\) fits. Otherwise bounded-grade persistence retains the entire
request. Each possible next cutoff uses only bounds already fixed.
We may therefore intersect all neighborhoods and maximize all bounds
in this finite sequence before seeing the request or the grid.
\end{proof}

In particular branch transfer at cutoff \(n\) requires no bounds
on the input grades.

\section{Existence of finite proof lists}\label{existence}

The grid must be wide enough both to support the original trees
and to justify joins. The two requirements lead to choices in
opposite directions.
\[
\begin{array}{ll}
 \text{ungraded anchors and minimum widths}
       &1\longrightarrow 2\longrightarrow\cdots\longrightarrow n,\\
 \text{actual widths and grade caps}
       &n\longrightarrow n-1\longrightarrow\cdots\longrightarrow 1 .
\end{array}
\]
In the first pass we choose finitely many words, called anchors,
without using any grade data. To see why the second pass can
respect \emph{any} prescribed minima, we examine the side tests first.

A sufficient grid yields finitely many rows by reading each \(C_1\)
color as its root label, grade vector and languages \(L(E)\) at
the successive coordinates. Let \(\mathcal T\) consist of the rows
of all colors true at some word. Every request a true color supports
is realizable with that word as root. Indeed, representatives with
the indicated true higher colors can be chosen recursively in each
witnessing template. The increasing class assignment gives all
comparisons, even when occurrences at the same image vertex use
different representatives. We allow \(\mathcal T\) as answers to
the cyclic side tests and then derive an ordered list containing
these rows.

\subsection{The side tests and the choice of widths}\label{joins}

Let \(p\) be idempotent and \((a,E,h)\) an idempotent true
\(i\)-color there with \(h<G_i\). By \eqref{full} we may attach
all lower full profiles at maximal grades. The resulting old row
has idempotent label and satisfies all splitting inclusions by
\eqref{permprod} and \eqref{pimult}. The middle language for
insertion is
\[
                            Z=L(\Pi_i(p)).
\]
For \(D\in Z\), the image of its root in a witnessing template
carries a higher color \(c\) serving the local higher request.
At some representative \(v\) of the assigned class the color \(c\)
is true. We have \(p\le_i v\), which at high tagged indices also
ensures equal slot support. Since the subtree at the root image
witnesses all the \(i\)-children, \eqref{full} makes
\((c,\Pi_i(v),G_i)\) a true color serving \(D\) at \(v\).
For \(i=1\) this is the entire request needed in the side test.
With an atom in place of \(p\) the same argument gives support
and alphabet inclusion at index one, using only \(p\le_1 v\).
At the remaining indices actual witnesses pass the finite tagging
check of \sect{cycles}.

For \(i>1\) we still need the join. Once the grid from \(i\)
upwards is fixed, the next width must work for \emph{every}
sufficient completion below it. A bound depending on any one
such completion would bring back the circular choice.

\begin{lemma}\label{joinwidth}
Fix a sufficient portion of a grid from \(i\) upwards, \(i>1\).
For all sufficiently large \(K_{i-1}\) the joins just described
succeed for every sufficient completion at lower indices.
\end{lemma}

\begin{proof}
If no uniform width sufficed, there would be failed joins with
\(K_{i-1}\) tending to infinity, possibly on different lower grids.
Let \(p_m,v_m\) be their distinguished words. On a subsequence
the finite upper data are fixed, including the template witnessing
the middle branch, its root image and the color chosen there.
By compactness \(p_m,v_m\) tend to limits \(p,v\) on a further
subsequence, as do the finitely many witnesses to the markings.
The old \(i\)-color remains true at \(p\). The fixed template
subtree with its limiting witnesses still serves every retained
expansion at \(v\), since all of them use only those markings.
Thus the new root's \(i\)-request can still be served at \(v\).
Moreover \(p_m\le_i v_m\) implies \(p\sim_{i-1}v\).

At the \((i-1)\)-class of \(p\) we apply Lemma~\ref{compactrep}
with neighborhoods preserving every true \(i\)-color available
in a class. These exist by closedness, finiteness of the upper
grid and the class-neighborhood argument of \sect{transfer}.
For every sufficiently late \(m\), adjoining \([p_m]\) as temporary
common root therefore allows any finite forest of \((i-1)\)-templates
above it to be reassigned to one fixed finite order above \([p]\),
preserving the colors.

All these forests fit a single template with the old \(i\)-color
at its root \([p]\). Below it we unfold the finite order into strict
chains, marking each endpoint by all \(i\)-colors true in its class
and omitting unused empty states. Equal steps stay at one vertex,
so a path reassigned to \(c,c,d\) with \(c<d\) uses just the
vertices for \((c)\) and \((c,d)\). The size of the template is
independent of \(m\), hence eventually at most \(K_{i-1}\).
Since \([p]=[v]\), the template is satisfied above \(v\) and
permits the old root together with all its unchanged
\((i-1)\)-children.

The branches of indices below \(i-1\) must move to the new root.
At each such index, branch transfer at \(p\) with cutoff \(n\)
works in the grid of the failure without input grade bounds.
The transferred branches are permitted at \(v\) as well, since
the corresponding \(\Pi\) profiles agree at \(p,v\) by lower
equivalence. Attaching the full lower profiles at maximal grades
at \(v\) by \eqref{full} supplies the missing supported join,
a contradiction.
\end{proof}

\subsection{Deriving the rows in order}\label{roworder}

Given any finite minimum widths, we may now choose \(K_n\)
meeting its minimum and then a sufficient \(G_n\). At each step
downwards Lemma~\ref{joinwidth} leaves us free to meet the next
minimum as well, before choosing a sufficient cap there. All
previous choices work for every subsequent sufficient completion.

Within the finite set of \(C_1\)-rows we form the least subset
closed under the ordinary rules, allowing \(\mathcal T\) as answers
to the cyclic side tests. For insertion we need only the middle
languages of grid downsets. We show that the subset contains
\(\mathcal T\) by induction on the root vector in lexicographic
order, highest index first.

At a given vector it suffices to derive the generator rows.
Products follow from \eqref{permprod} and decreases from weakening.
A limit requires no new row, since the finite row coordinate of
a convergent sequence is eventually constant. The all-zero
generators are atoms, whose tests we checked in \sect{joins}.

As in \sect{truth}, let \(s\) be the smallest index with positive
root grade in a nonzero vector. The old \(C_s\)-color at grade
\(h_s-1\) extends by \eqref{full} to a true color with all lower
profiles full and lower grades maximal. The table compares their
root grades at each index \(r\).
\[
\begin{array}{c|ccc}
 \text{index }r & r>s & r=s & r<s\\ \hline
 \text{old row} & h_r & h_s-1 & G_r\\
 \text{new row} & h_r & h_s & 0
\end{array}
\]
Since the first change occurs at \(s\), the old row is available
by induction, regardless of the lower caps. For a retained
generator promotion and weakening suffice. For an enlargement at
\(p\), insertion at \(s\) uses the side tests of \sect{joins},
with \eqref{permprod} applied twice to \(E\Pi_s(p)E\). The rule
allows the lower grades
to return to zero, and weakening gives the required permissions.

Listing rows in order of first derivation puts every ordinary
premise before its conclusion. The cyclic tests remain valid
because the resulting list contains \(\mathcal T\).

\subsection{One list for arbitrary tree queries}\label{arbitrary}

We return to the first pass. Arbitrarily many higher requests
may occur on one lower skeleton, so we must bound the number of
distinct representatives needed there before choosing a grid.

The ungraded profiles of \sect{profiles} now use all comparison
indices and the tagged convention when applicable. The same wqo
and closedness proof applies. At index one, Lemma~\ref{select}
supplies finitely many anchors whose full profiles dominate those
of all words. Suppose the anchors at \(i\) have been fixed, and
consider one of them, \(u\).

Above \([u]\) at index \(i\), the neighborhoods in
Lemma~\ref{compactrep} can be chosen to preserve realizability of
all ungraded local higher requests, by Lemma~\ref{select} and the
finite class cover in \sect{transfer}. Thus the skeleton classes of
any feasible \(i\)-branch above \(u\) can be reassigned increasingly
into a fixed finite order above \([u]\), with \([u]\) adjoined
as a temporary root. The finitely many representatives from the
cover of each class serve all higher occurrences, allowing a
different representative at each occurrence.

Unfolding the order into trees of strict chains starting at each
possible first class lets equal steps stay at one vertex. The
maximum of \(1\) and the sizes of all these unfoldings over the
anchors gives the lower bound we impose on \(K_i\). For \(i+1\) we retain the
old anchors and add the chosen representatives. This construction
ends at \(n\) and uses no grades, so its minima are available
before the descending choices of \sect{roworder}.

\begin{proof}[Completion of the proof of Theorem~\ref{finite}]
In the sufficient grid of \sect{roworder} with these minima, each
anchor has a true color consisting of its label and all full profiles
at maximal grades, by repeated application of \eqref{full}. We prove
by descending induction from \(n+1\) that every feasible ungraded
\(i\)-request at an anchor \(u\) has a grading supported by this
color. The label case is immediate. At the induction step the
root's local higher request can use \(u\) again, since it remains
an anchor. For each \(i\)-branch the reassigned classes determine
an unfolding. Its vertices carry the full higher colors of the
selected representatives. These are higher anchors, so induction
serves every local higher occurrence. The template fits the minimum
width, is satisfied above \(u\) and permits the graded branch.
All branches therefore attach to the same full root color.

At index one the dominating anchors serve every realizable
ungraded tree. If every query tree is realizable, the ordered
list above passes the query test. Conversely, Proposition~\ref{soundlist}
proves that test sound. The anchors and widths have served only to
prove existence of a successful finite list. The algorithm enumerates
annotated lists themselves and checks their regular inclusions.
Together with the finite witnesses for failure in \sect{profiles},
this gives a terminating decision in Theorem~\ref{finite}. The
stopping test and synthesis of \sect{search} now complete the
proofs of Theorems~\ref{modelthm} and~\ref{main}.
\end{proof}

\section{Successor and mixed levels on infinite words}\label{extensions}

The two mixed-level problems have a common restriction. At a
vertex where different levels meet, every test must be evaluated
on the same word. This is why the successor coding below depends
only on the automata. We can solve each mixed-level problem for
order alone and then use one coding for all levels in the tree.

\subsection{A common coding for successor}\label{succproof}

We adapt the two directions of the transfer of Place and
Zeitoun~\cite[Theorem~7.6 and Propositions~7.10 and~7.12]{PZSucc}.
A successor test can inspect a long interval by naming consecutive
positions. We can put that interval on a letter as a tag, but the
length needed depends on the test. To obtain a fixed alphabet
from the automata alone we shall instead expand short factors of
idempotent image. Only the number of copies will depend on the
finite family of tests.

\paragraph{Local tags and quantifier blocks.}
Let \(\rho_d\) tag a position by the length-\(d\)
factor starting there, for \(d\ge1\). Every existential test in
\([<,S]\) comes from an order-only existential test on \(\rho_d\)
for sufficiently large \(d\). Indeed, each complete atomic diagram
of the witnesses orders their distinct positions and groups consecutive
positions into runs. The diagram prescribes a word at each run, with
at least one unused position between successive runs. The tags at
the starts identify these words. Existential variables can require
at least as many positions between successive starts as the length
of the earlier run. This realizes the prescribed gaps, including
all negative successor atoms. Conversely a tag can be checked by
guessing consecutive positions and its negation by testing the
other tags.

For the general transfer with \(\min\) we also need backward tags.
Let \(\tau_d\) tag a letter by the last \(d\)
letters strictly before it, or the entire shorter prefix. Each
exact tag is checked existentially with successor and the
first-position predicate. Its negation is a disjunction of other
tags. Thus either polarity also admits a universal description.
In the matrix of an order-only positive test on tagged words we
can therefore substitute tag descriptions of the polarity of the
last block. The resulting inverse image is a positive test with
\(\min\) at the same level.

Conversely every positive test with \(\min\) comes from an order-only
test at the same level on \(\tau_d\) for some \(d\). In the game
of~\cite[Proposition~6.10]{PZSucc} adapted to this setting, there
are \(q\) single-position moves and at most \(k-1\) switches,
starting on the left and counting an initial switch.
A winning reply strategy in the order-only game on
\(\tau_{2^q}\)-tagged words for \(q+2^q\) moves suffices in the
game with successor and \(\min\) for \(q\) moves. For the induction
on \((q,k)\) in lexicographic order we include finite words, where
we also assume equal suffixes up to length \(2^q\) and require
preservation of both endpoints and emptiness. At \(q=0\) the
suffix assumption detects emptiness. An initial switch reduces
\(k\) with the words reversed.

For a first move at \(x\) on the left, set \(h=2^{q-1}\).
We can cancel a common tagged suffix of length \(l\le h\)
from finite words at a cost of \(l\) moves. A reply to a prefix
move that entered this suffix could be defeated by playing the
\(l\) suffix positions in order on the moving side, without a
switch~\cite[Lemma~6.9]{PZSucc}. If fewer than \(h\) positions
follow \(x\), the reply can be at the same distance from the end.
By the \(2h\)-suffix assumption the terminal pieces from \(x\)
onwards agree even after tagging to length \(h\), and the prefixes
before \(x\) agree on suffixes up to \(h\). Cancelling the terminal
pieces from the truncated tagged words leaves the induction
hypothesis on the prefixes. The right pieces are identical.

Otherwise a move at \(x+h\) in the tagged game leaves a full
window behind it. The reply and its tag give decompositions
\[
                u a w b z,\qquad u' a w b z',
                       \qquad |aw|=h ,
\]
where the simulated move matched the two \(b\)'s. The reply to
the original move is at the indicated \(a\). The tags give equal
suffixes of \(u,u'\) up to length \(h\). To the left of \(b\),
truncating tags to \(h\) and cancelling the common tagged suffix
\(aw\) costs \(h\) moves. This leaves \(q-1+h\) moves on
\(\tau_h(u),\tau_h(u')\), enough for induction.

On the right of \(b\), truncation to \(h\) followed by prepending
the common freshly tagged \(wb\) gives the comparison of
\(\tau_h(wbz),\tau_h(wbz')\) needed by induction on \(q\).
Indeed \(|wb|=h\), so the tags beyond \(b\) are unaffected.
In the finite case these right pieces have equal suffixes up
to \(h\). Each interval sees a
subsequence of the moves, with at most the global switch budget
including any initial switch. The strategies preserve adjacency
across the selected position by their endpoint and emptiness tests.

For fixed move and switch bounds there are finitely many types.
The distinguishing-formula argument of Lemma~\ref{lifting}, with
one move at a time and a reversal consuming a switch, defines their
positive cones within the block bound. For \(q\) equal to the
number of quantifiers of the given sentence, the union of the
cones of accepted tagged words therefore gives the desired test.
Any finite family can use a common larger \(d\) by truncation of tags.

\paragraph{One window and a variable expansion.}
The window for a single test might be arbitrarily long. A bounded
window suffices to locate a factor we can repeat. Let
\(M_+=\mu(A^+)\) be the image of the nonempty words and \(E\) its
set of idempotents. We seek the least \(D\) such that every word
of length \(D\) has a nonempty factor of idempotent image. While
no such factor has appeared, the set \(T\) of images of nonempty
suffixes records all possible beginnings of one. Starting at
\(\varnothing\), the transition on \(a\) gives \(\{\mu(a)\}\cup
T\mu(a)\), stopping on contact with \(E\). The reachable
nonstopping states are acyclic. A cycle would give
an infinite word avoiding all such factors, contrary to the
homogeneous cuts of \sect{compact}. Hence \(D\) is one plus the
longest nonstopping path length, with
\(D\le2^{|M_+|-|E|}\). This minimum concerns the idempotent-factor
condition only.

A position \(i\) is marked if some factor starting there, of length
between \(1\) and \(D\), has idempotent image. Let \(w_i\) be
the shortest such factor, or \(1\) at an unmarked position. Every
interval of \(D\) positions contains a mark. Our code \(\eta\)
tags each position by its forward factor of length \(2D\), and
in the case with \(\min\) also by one bit indicating the first
position. Overlap of successive windows and correctness of the
first-position bit, when present, are regular conditions. Since
each window retains the current letter, the coded image of each
original label fiber is regular as well. The tag checks above
pull an order-only positive test back through \(\eta\) effectively
at the same level.

For \(d\ge1\) define the expansion \(\gamma_d\) on a coded
letter at position \(i\) of a word \(x\) by
\[
                            w_i^d\,x(i).
\]
This nonerasing substitution generally changes the word. We need
two facts about it. The automata must retain their labels, and
order-only tests on the fixed code must be able to read the longer
tags of the expanded word.

For label preservation the difficulty is that infinitely many
insertions may straddle the boundaries of the blocks used to
evaluate a run. Following the idea of~\cite[Lemma~7.15]{PZSucc},
we color intervals by the pair of products before and after
expansion. Homogeneous boundaries as in \sect{compact} may be
spaced at least \(D\) apart. Absorbing one interval into the
prefix gives linked pairs \((s,f),(t,g)\) for the two words,
with \(sf=s,\ tg=t\) and \(f^2=f,\ g^2=g\). We claim
\[
                        tf=s,\qquad gf=f,\qquad fg=g.
\]

In a finite word the product is unchanged by insertions whose
witnessing factors are contained in the word. Indeed, in order
from right to left, the suffix starting at the next mark still
has its plain product, which absorbs the inserted power on the
left. Appending one plain interval to the prefix ensures that
all witnesses for insertions in the prefix fit, giving \(tf=s\).
Likewise two intervals with insertions only in the first give
\(gf=f\).

Within a single interval \(g=f\) if every witness fits. Otherwise
let \(i\) be the \emph{first} mark whose witness crosses the right
boundary. The plain product \(b\) from this mark to the boundary
is a prefix product of the witness, say \(\mu(w_i)=b r\). For the
expanded product \(a\) before this mark in the interval we still
have \(ab=f\), since the finite argument applies to all earlier
insertions. The idempotence of \(b r\) therefore gives
\(g=a(b r)^d c=f r c\), with \(c\) the remaining product. Hence
\(fg=g\), and we can regroup the infinite products to obtain
\[
              t g^\infty=t(fg)^\infty=t f(gf)^\infty=s f^\infty .
\]
Here the products denote infinite labels evaluated on any
representatives of the indicated nonempty blocks.

To read the longer tags it suffices that \(\rho_{d+1}\gamma_d\)
act by substitution on individual coded letters, for valid codes.
Even the last position of the block at \(i\) needs only \(d\)
letters beyond that block. The next mark strictly after \(i\)
lies at most \(D\) positions ahead, and its witness has length at
most \(D\). Thus the window of length \(2D\) at \(i\) determines
both the intervening plain letters and the witness at that mark.
The power inserted there supplies at least \(d\) letters, so every
forward tag in the current block is determined.

These forward tags suffice for existential tests without \(\min\).
For the other cases we recover the backward tags by shifting the
window. For any infinite word \(y\),
\[
                   \tau_d(y)=h_d(y)\,\lambda(\rho_{d+1}(y)).
\]
Here \(h_d(y)\) is the first \(d\) tagged positions, and
\(\lambda\) reads a length-\((d+1)\) window as its last letter
tagged by the preceding \(d\) letters. In particular, for
\(y=\gamma_d(\eta(x))\), the first coded letter determines
\(h_d(y)\). With the first-position bit the identity of this
letter is checked by an order-only existential test. Without
that bit we are now at level \(k\ge2\), where the same check
uses an existential position and a universal test that nothing
precedes it. For each possible first letter the left quotient
by the corresponding fixed prefix \(h_d(y)\) preserves the level
by \sect{compact}. Only the substitution remains.

A position after a nonerasing substitution is described by a source
position and a valid offset in its image. Existential quantifiers
give finite disjunctions over offsets and universal ones give
conjunctions, with each choice guarded by validity. Atomic comparisons
then depend only on labels, offsets and order. Hence any finite
family of positive tests in the desired signature pulls back
through a \emph{single} \(\gamma_d\) to order-only positive tests
at the same level on valid codes. The number of quantifiers may
increase.

\begin{proof}[Proof of Corollary~\ref{strong}]
The finite tests we use on the original words are the pullbacks
through \(\eta\) of the family computed by Theorem~\ref{modelthm}
for order on the coded alphabet, with automata for the coded label
fibers. If a tree has a solution for these finite tests, ordinary
representatives at its vertices can all be coded by \(\eta\).
Their order-only vectors and refined automaton labels solve the
coded finite query. Exactness gives a compact solution, still in
the prescribed coded fibers.

To recover a solution in the original signature, it suffices by
compactness to meet each finite family of tests. One value of
\(d\) pulls the entire family back through \(\gamma_d\) at every
vertex. By clopenness and density we may replace each compact
point by an ordinary valid code in the same prescribed fiber,
preserving truth on all these order-only tests. Expanding the
representatives preserves the original labels and realizes every
comparison and agreement for the given family. Projection gives
the converse.

Since pullback can increase the number of quantifiers, we find
the least bound afresh in the desired signature. We compare the
regular query languages for successive bounds with the one just
computed. This search terminates by the time the bound includes
all the pulled-back tests in prenex form. Synthesis and minimization
of the number of positive tests now follow as in \sects{synthesis}{budget}.
\end{proof}

\subsection{A level-one skeleton with higher branches}\label{mixedproof}

At a vertex shared by the two levels, the higher comparisons
constrain the choice of period. We can nevertheless change that
period for the incoming comparison of a level-one branch as long
as the alphabet is preserved.

\begin{proof}[Proof of Corollary~\ref{twolayers}]
In the finite structure a point is a triple
\((\nu(x),v_1(x),v_k(x))\), where \(v_1,v_k\) record the two
families of tests on the same word \(x\). We begin with order alone
and comparison edges of nondecreasing indices. Deleting the
\(k\)-branches leaves a level-one tree. At each remaining vertex
the choice of word must accommodate both the outgoing level-one
edges and the attached \(k\)-branches.

A certificate proposes a regular language \(L\) of such \(N\)-labeled
trees. For a finite-sort profile \(H\) with indices \(1,k\), write
\(H^\circ\) for its demands, keeping the edge indices, and
\(\br_1(H)\) for its permitted level-one branches with the incoming
edge removed. The certificate contains finitely many entries.
Each entry has a realizable stem profile \(H\), a state \((P,Y)\)
from a checked level-\(k\) certificate of \sect{states} with
period label \(m\), and another realizable profile \(R\) with
indices \(1,k\), label \(m\) and \(R\subseteq RR\).
Theorem~\ref{finite} checks \(H,R\), while the state \((P,Y)\)
keeps its original indices and phase test.

In the following formula the two arguments after the root label
specify the allowed branches with incoming indices \(1,k\),
respectively. The required inclusion puts \(L\) inside the
union, over all entries, of
\[
           H^\circ\,\rooted\bigl(\Inf(m),\ \br_1(R)L,\ Y\bigr).
\]
Here \(\br_1(R)L\) is the pointwise product on matching shapes
and indices. With \(L\) fixed in the certificate this is a
regular inclusion. No phase comparison between entries is required.

For soundness we induct on tree height. After removing the stem
factor, \sect{soundinf} supplies one idempotent \(V\) of label
\(m\) serving all specified \(k\)-branches above \(V^\infty\).
Powering a realizer of \(R\) gives an idempotent of the same
alphabet realizing \(R\). Hence every branch in \(\br_1(R)\)
is realizable above \(V\), since its incoming comparison sees
only the level-one theory of the source. For a requested
level-one branch in the product, say \(d z\) with
\(d\in\br_1(R)\), \(z\in L\), we thus have a realization of \(d\)
above \(V\) and, by induction, one of \(z\) with some root \(y\).
Since \eqref{lastgap} gives \(V^\infty\le_1 V y\), the product
of these realizations attaches to the same \(V^\infty\) as all
the higher branches. The stem factor then restores the whole tree.

For completeness let \(L\) consist of all realizable comparison
trees of this form. It is regular by the two successive skeletons
of \sect{wqo}. At the root, which has no incoming edge, root labels
are ordered by equality and the sets of branches of each index
by domination. Lemma~\ref{select} applies with the same two skeletons
on \(X\), so finitely many actual roots serve all trees. For each
such \(x=s p^\infty\), with phase chosen for \(k\), the entry uses
the full profiles of \(s,p\) for \(H,R\) and the level-\(k\)
certificate starting at \(p\) from \sect{completeinf}.
After lifting the stem cut down the tree, the state serves the
\(k\)-branches of the remaining factor. On each level-one edge
leaving the root, lifting \(p\cdot p^\infty\) and propagating that
cut down its branch gives precisely a factor in \(\br_1(R)\)
and a residual tree in \(L\), as required.

The search of \sect{search} now works on nondecreasing comparison
trees with the same bound \(r\) at both levels. The weak maps on
the two skeletons preserve feasibility also at finite bounds.
Thus compactness supplies an exact bound and the certificates
make one computable.

We can remove the restriction on edge order even at a common
finite bound \(r\) (cf.~\cite[Lemma~5.3 and Definition~10.2]{BCPS}
for finite words). Every \(k\)-edge preserves level-one truth
in both directions, since the negation of a level-one test is
available at \(k\) without additional quantifiers. Thus both
endpoints of a level-one edge may move to the top vertices of
their respective connected \(k\)-components, as in the path of
\sect{mixed}. The resulting rooted tree has nondecreasing indices
and exactly the same solutions.

For a finite list of \(b\) tests across both levels, the expansion
of \sect{search} replaces each level-one agreement component by
a chain repeating a listing \(b+1\) times. Each occurrence carries
a copy of all its attached \(k\)-branches. The level-one comparison
edges between successive components run from last to first.
Within each copy we likewise expand the level-\(k\) agreement
components, including the attachment vertex if it belongs to the
component. Each listing starts at the top vertex. At an attachment
all incident level-one edges stay at the first vertex of the
expanded \(k\)-chain.

A solution at bound \(r\) copies to this tree of comparisons.
In a full solution we select a constant listing at level one
and retain the copies attached at its occurrences. Within each
retained \(k\)-component we select constant listings at level \(k\).
The attachment vertex may now be a later occurrence on a
\(k\)-chain, which preserves all level-one tests. This realizes
the finite list, and compactness gives the full solution. Since
the reduced comparison trees are themselves allowed, the least
common bound is unchanged.

In either successor signature the code \(\eta\) of \sect{succproof}
is independent of the level, and one \(d\) suffices for both finite
test lists. Without a first-position predicate, level-one tests
need only forward tags, while higher tests can inspect the first
coded letter. With the predicate, the first-position bit is available
at both levels. The same expansion therefore works on every edge,
and the proof of Corollary~\ref{strong} applies to the two families,
including a fresh search for the least common bound in the chosen
signature.
\end{proof}

\subsection{Sharing a period at levels two and three}\label{threeproof}

The previous argument treated the higher branches separately
from the level-one skeleton. With two higher indices we must also
place the exits of both kinds in one period.

\begin{proof}[Proof of Corollary~\ref{firstthree}]
We work first with order alone and nondecreasing comparison trees.
A state has a realizable profile \(P\) on all three indices, of
nonempty idempotent label \(m\), with \(P\subseteq PP\), and a
regular language \(Y_i\) for each incoming index \(i\).
The stem and the initial query use all three indices. Below an
edge of index \(i\), only indices \(r\ge i\) can occur.

For a profile \(H\), let \(\br_i(H)\) consist of its permitted
\(i\)-branches with the incoming edge removed. We write
\(H_{\ge i}^{\bullet}\) for the demands of \(H\) restricted to
indices at least \(i\). Thus
\[
      H_{\ge i}^{\bullet}
         =\rooted\bigl(\mu_H,(\br_r(H))_{r=i}^3\bigr),
\]
where the subtree at each child attached by an \(r\)-edge must
belong to \(\br_r(H)\). The list of children may be empty.

\begin{samepage}
For an exit at \(i=2\) or \(3\) with child state
\((Q,Y'_1,Y'_2,Y'_3)\) of label \(n\), the language served is
\[
       \br_i(P)\,D_{\ge i}^{\bullet}\,C_{\ge i}^{\bullet}\,
       \rooted\bigl(\Inf(n),(Y'_r)_{r=i}^3\bigr).
\]
The factors in this product have the same shape and edge indices.
In particular, at \(i=2\) the last factor may request branches
from both \(Y'_2\) and \(Y'_3\) at the \emph{same} child state.
At \(i=3\) only \(Y'_3\) is available.
\par
\end{samepage}
At \(i=1\) the rule of \sect{one} gives the product with the
\(C\) factor omitted and all three indices available below
the root. For each \(i\) the union over exits of that index
must contain \(Y_i\).

Only the restriction \(P_+\) of \(P\) to indices \(2,3\) enters
the block construction for \(i=2,3\). In place of the joint phase
test and \eqref{exits} we require
\[
 \begin{gathered}
 D\to_{i-1}U,\quad C\to_{i-1}\widehat T_1,\quad
 Q\to_{i-1}\widehat T_2,\qquad
 P_+\subseteq U\widehat T_1\widehat T_2\widehat T_3 R .
 \end{gathered}
\]
At \(i=3\) the labels \(m,n\) must also record the same alphabet.
The profiles \(D,C,Q\) have all three indices, while those on
the right of the inclusion use only \(2,3\). An arrow with
subscript \(a\) allows every demand of the target as an incoming
\(a\)-branch of the source. The compactness argument of
\sect{profiles} applies since every target index is at least
\(a\). All profiles must pass the realizability test of
Theorem~\ref{finite}. The remaining tests are the regular
inclusions of \sect{states} with incoming indices retained.

We prove by induction on height that for any three finite lists
from \(Y_1,Y_2,Y_3\) one idempotent \(V\) of label \(m\) realizes
\(P\) and serves all three lists above \(V^\infty\). We prescribe
no class for \(V\). For each requested branch of index \(2\) or
\(3\), induction supplies one idempotent \(W'\) realizing \(Q\)
and serving all the children of the last factor above \((W')^\infty\).
The realizers of \(D,C,\widehat T_3,R\) may be chosen independently.
The three arrows, the last applied to this \(W'\), then give a
block \(u t_1 t_2 t_3 r\) realizing \(P_+\). For a nonempty
list of blocks, their concatenation \(F\) gives the period
\(V=F^\omega\). When both higher lists are empty, the factorial
power of a realizer of \(P\) suffices.

Splitting shows that every nonempty product of the blocks realizes
\(P_+\), hence so does \(V\). In fact \(V\) realizes \(P\).
An independent realizer of \(P\), raised to its idempotent power,
has the same alphabet as \(V\), hence the same level-one theory.
This supplies all missing incoming level-one branches at \(V\),
including their higher descendants.

The point where the two kinds of blocks interact is the suffix
\(Z'\) of \sect{soundinf}. For the exit in a block of index \(i\)
we need \(Z'\sim_{i-2}(W')^\infty\), which is automatic for \(i=2\).
For \(i=3\) both tails contain every scattered word over the
alphabet of \(m\) and no other letters. Indeed, \(Z'\) ends in
\(F^\infty\), its finite part uses only letters of \(F\), and
\(W'\) has the same alphabet by the exit check. This argument
works even when every other block has index two. The two last-gap
comparisons of \sect{soundinf} therefore apply at levels \(i-1\)
and \(i\), in that order. For the prefix \(J\) preceding the
chosen block in \(F\), the profile \(P_+\) at \(VJ\) suffices
because \(\br_i(P)=\br_i(P_+)\) for \(i=2,3\). The level-one
exits use the full \(P\) at \(V\) as in \sect{one}, so all
requests start at the same \(V^\infty\).

For completeness, every nonempty idempotent is already in a
maximal rotation class at both alignment levels. At zero there
is only one class, and at one all normalized rotations have the
same alphabet and are idempotent. Thus the construction with
full profiles in \sect{completeinf} works for each incoming
index at the very same \(p\). For index three \eqref{phaseeq}
supplies the required alphabet equality. Restricting the product
profiles to \(2,3\) preserves the product identity. Finite selection
over all nonempty idempotents applies to the full profile and
the three branch languages together, then to the exit tuples at
each selected state. A dominating child preserves its label and
the arrow out of \(Q\).

The bound search now uses three successive skeletons. Level-one
edges move to the tops of components with higher indices, then
level-two edges move within those components. Agreements expand
in the same order, with the higher branches copied at every
occurrence. At each step a higher edge preserves lower tests in
both directions even at the common bound. When the representative at a
level-three attachment changes, the entire chain agrees at both lower
levels, so the level-one and level-two comparisons already recovered at
that attachment remain valid. Thus the selection of
constant listings in \sect{mixedproof} applies successively at all
three indices. The same code and a single expansion for all three
finite lists transfer the result to either successor signature.
\end{proof}

At level four the same argument would have to align periods at
level two. Already the idempotents \(p_n=(a^n b)^\omega\),
\(n\ge1\), have pairwise distinct level-two theories. For instance,
for \(t\ge1\) a positive test can ask for \(t\) strictly increasing positions
such that every position up to and including the last of them
carries \(a\). On every positive power of \(a^n b\), and hence
on \(p_n\), this holds exactly when \(n\ge t\).

A prefix test can change under rotation, whereas a test for a
finite contiguous factor survives every normalized rotation.
Indeed, if \(q=vu\) is a normalized rotation of an idempotent
\(p=uv\) as in \sect{phase}, then \(pu=u\) and \(vp=v\), whence
\[
                         q=vpu,\qquad p=uqv .
\]
Thus each word is a factor of the other, so they have the same
finite contiguous factors. A positive level-two test for \(ba^tb\)
chooses its positions in order and universally excludes intervening
positions between successive choices. On \((a^n b)^m\) with \(m\ge2\) it holds
exactly when \(n=t\). The test is clopen, so the same is true
on \(p_n\) and hence on every normalized rotation of \(p_n\).

In particular, even choosing a maximal rotation for each period
leaves infinitely many distinct phases. No finite refinement of
the alphabet label can determine them all. The finite tests of
Theorem~\ref{modelthm} preserve existence of solutions with given
labels, a property that does not require classifying individual
periods. Whether a different construction can handle arbitrary
mixtures of levels on infinite words remains open.

\section{Scope and verification}\label{scope}

On infinite words Theorem~\ref{modelthm} allows arbitrary branching
at one input level. Corollaries~\ref{twolayers} and~\ref{firstthree}
allow levels \(1,k\) or \(1,2,3\) together in each fixed signature.
Each successor signature has its own test family. The freedom to use
\emph{any} nondecreasing indices in Theorem~\ref{finite} concerns
the finite factors. None of these results uses group predicates.

\subsection{Finite checks}\label{verification}

The companion program \texttt{verify.py} checks bounded instances.
For example, on ultimately periodic words its comparison game
retains an infinite final gap. For two blocks the program compares
the game with an independent enumeration of atomic diagrams.
It also checks B\"uchi transition effects against state-position
graphs, tests insertion, rotation, the last gap and two-slot cuts,
and compares bounded covers with common-source obstructions.
In the sample finite aperiodic quotient every qualifying sandwich
is diagonal.

The branching test uses the middle vertex of \sect{intro}. In a
mixed-level example the program tries both orders of two blocks.
A prefix of two turns that works with one position per round
fails for the level-three targets with two positions per round.
For each of two level-four exits the program prepends a \(b\) to
the suffix. This preserves its alphabet but breaks the comparison
from the modified tail to the child repetition in the level-two
game with one position per round. These examples use ordinary
blocks and do not construct the joint certificate.

For Corollary~\ref{minimum} the program compares the thresholds
with exhaustive choices of upsets on partial orders of up to four
points for every partial assignment of demanded bits. For successor
it checks the window on a sample recognizer and compares acceptance
from every state before coding and after expansion. The program
does not compute sufficient test families, implement the unbounded
proof-list search or prove the successor transfer.

\subsection{Formalization}\label{formalization}

Independently of the finite checks, the Lean~4 formalization proves
the compact obstruction
(Proposition~\ref{bad}), the path criterion (Lemma~\ref{pathslemma})
and the selection of increasing representatives
(Lemma~\ref{compactrep}). For arbitrary B\"uchi inputs it verifies
complementation, formula compilation and the affirmative searches
for covers at every level in both fragments.

For the positive level-one case of Theorem~\ref{main}, Lean verifies
a separate decision procedure. Suppose no word accepted by an
\(n\)-state automaton contains \(v\) as a scattered subword.
The proof deletes letters from \(v\) to obtain a pattern \(u\)
of length at most \(n\) that is still absent. Every infinite word
containing \(v\) contains \(u\), so the search need consider only
finitely many patterns.

For Theorem~\ref{modelthm}, Lean proves that one finite family
suffices for all trees at a common level, including agreement edges,
and verifies minimization given a sufficient quantifier bound.
Computing an initial bound in general remains outside the proof,
as does the chain automaton of \sect{model}. For Theorem~\ref{finite}
the formal result concerns a \emph{fixed} demand. On a compact
Hausdorff space with closed label fibers and clopen tests, its
failure has a finite witness.

Several arguments are formalized under explicit hypotheses.
For example, cut lifting in Lemma~\ref{lifting} assumes a
continuous product and closure of the test families under
concatenation. The proofs of insertion (Lemma~\ref{insert}),
cofinal completion (Lemma~\ref{cofinal}), the last gap
(Corollary~\ref{last}), rotation (Lemma~\ref{turn}) and finite
selection (Lemma~\ref{select}) likewise assume properties of the
spaces, products and comparisons. Verifying these hypotheses on
the word spaces and proving the iteration assertion of
Lemma~\ref{lifting} are not yet formalized in Lean.

The formalization does not cover the full algorithms of
Theorems~\ref{main}, \ref{modelthm} and~\ref{finite}, the
optimization and extensions in Corollaries~\ref{minimum}--\ref{firstthree},
or the proofs of Proposition~\ref{soundlist} and Lemmas~\ref{bound},
\ref{transferlemma} and~\ref{joinwidth}.

\section*{Author contributions and use of AI}
\pdfbookmark[1]{Author contributions and use of AI}{contributions}
Qian Peng and Peiwei Wu conceived the research program, shaped the algorithmic framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean 4 formalization, verification scripting, and manuscript drafting.


\begin{thebibliography}{99}
\pdfbookmark[1]{References}{references}
\raggedright
\setlength{\itemsep}{7pt plus 1pt}

\bibitem{BCPS}
C.~Barloy, M.~Cadilhac, C.~Paperman and H.~Straubing.
\emph{The alternation hierarchy of first-order logic on words is decidable}.
\href{https://github.com/michaelcadilhac/dotdepth}{Preprint and source (2026)}.

\bibitem{CPP}
O.~Carton, D.~Perrin and J.-\'E.~Pin.
A survey on difference hierarchies of regular languages.
\emph{Logical Methods in Computer Science} \textbf{14}(1) (2018),
article~24. \doi{10.23638/LMCS-14(1:24)2018}.

\bibitem{CGM}
T.~Colcombet, S.~van Gool and R.~Morvan.
First-order separation over countable ordinals.
In \emph{Foundations of Software Science and Computation Structures}
(FoSSaCS 2022), Springer, 264--284.
\doi{10.1007/978-3-030-99253-8_14}.

\bibitem{HK}
V.~Henriksson and M.~Kufleitner.
Deciding \(\mathrm{FO}^2\) alternation for automata over finite and
infinite words.
In \emph{Developments in Language Theory} (DLT 2021),
Springer, 180--191. \doi{10.1007/978-3-030-81508-0_15}.

\bibitem{KL}
M.~Kufleitner and A.~Lauser.
Languages of dot-depth one over infinite words.
In \emph{Logic in Computer Science} (LICS 2011), IEEE, 23--32.
\doi{10.1109/LICS.2011.24}.

\bibitem{KW}
M.~Kufleitner and T.~Walter.
Level two of the quantifier alternation hierarchy over infinite words.
\emph{Theory of Computing Systems} \textbf{62}(3) (2018), 467--480.
\doi{10.1007/s00224-017-9801-x}.

\bibitem{Li}
\emph{Separation at every half level of concatenation hierarchies
with finite or group bases}.
\href{https://github.com/VictorLiwentao/math/tree/main/docs/research-notes/regular-languages/dot-depth}{W.~Li's research archive, preprint (2026)}.

\bibitem{Place}
T.~Place.
Separating regular languages with two quantifier alternations.
In \emph{Logic in Computer Science} (LICS 2015), IEEE, 202--213.
\doi{10.1109/LICS.2015.28}.

\bibitem{PW}
Q.~Peng and P.~Wu.
\emph{Uniform Decidability of All Integer Levels of the Dot-Depth and Straubing--Th\'erien Hierarchies}.
Preprint~(2026).
\href{https://github.com/zxcipo753/uniform-decidability-all-integer-levels-dot-depth-straubing-therien}{Manuscript and source including the finite model theorem}.

\bibitem{PWG}
Q.~Peng and P.~Wu.
\emph{Covering, Separation, and Membership at All Positive Integer Levels Over a Group Basis}.
Preprint~(2026). \doi{10.5281/zenodo.25776891}.

\bibitem{PerPin}
D.~Perrin and J.-E.~Pin.
First-order logic and star-free sets.
\emph{Journal of Computer and System Sciences} \textbf{32}(3) (1986), 393--406.
\doi{10.1016/0022-0000(86)90037-1}.

\bibitem{PPZ}
T.~Pierron, T.~Place and M.~Zeitoun.
Quantifier alternation for infinite words.
In \emph{Foundations of Software Science and Computation Structures}
(FoSSaCS 2016), Springer, 234--251.
\doi{10.1007/978-3-662-49630-5_14}.

\bibitem{PZ}
T.~Place and M.~Zeitoun.
Separating regular languages with first-order logic.
\emph{Logical Methods in Computer Science} \textbf{12}(1) (2016),
article~5. \doi{10.2168/LMCS-12(1:5)2016}.

\bibitem{PZSucc}
T.~Place and M.~Zeitoun.
Adding successor: a transfer theorem for separation and covering.
\emph{ACM Transactions on Computational Logic} \textbf{21}(2) (2020),
article~9. \doi{10.1145/3356339}.

\bibitem{Simon}
I.~Simon.
Factorization forests of finite height.
\emph{Theoretical Computer Science} \textbf{72}(1) (1990), 65--94.
\doi{10.1016/0304-3975(90)90047-L}.

\bibitem{WZ}
H.~Wu and L.~Zhao.
\emph{Every Level of the Dot-Depth Hierarchy Is Decidable}.
Preprint~(2026). \doi{10.48550/arXiv.2612.46894}.

\end{thebibliography}
\end{document}